\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\AR}{AR}
\DeclareMathOperator{\GR}{GR}
\DeclareMathOperator{\SR}{SR}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\corank}{corank}
\DeclareMathOperator{\crk}{crk}
\DeclareMathOperator{\ncrk}{ncrk}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Stab}{Stab}

\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Seg}{Seg}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\GL}{GL}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\cO}{\mathcal{O}}

\newcommand{\cI}{\mathcal{I}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\fp}{\mathfrak{p}}

\title[Higher-Order Slice-Rank Stability and Geometric Rank $\le 3$]{Higher-Order Slice-Rank Stability,\\
Weighted $G$-Stable Rank Rounding, Non-Commutative Rank,\\
and Complete Classification of Geometric Rank $\le 3$ Tensors}

\author{Tejasvi Singh Tomar}

\date{December 2026}

\begin{document}

\begin{abstract}
We study the relationships among the slice, geometric, analytic, and non-commutative ranks of tensors over non-closed fields, both at arbitrary order $d \ge 2$ and for low-rank order-$3$ tensors. We determine the optimal universal rounding constant $C(\alpha)$ comparing slice rank to Derksen's weighted $G$-stable rank for all orders $d \ge 2$ and positive weight vectors $\alpha$, yielding a tight upper bound on $F$-slice rank in terms of the mode-wise slice counts over $\overline{F}$ that is sharp over finite fields and number fields. From any cyclic Galois extension of degree divisible by $d$, we construct explicit order-$d$ simplex tensors showing that slice-rank stability equals $d/2$ over any number field, that analytic rank oscillates across finite-field extensions with normalized amplitude approaching $(d-2)/2$, and that integral models have analytic-rank ratios approaching $d/2$ across primes. For matrix spaces of commutative rank $r$, we prove a characteristic-free bound $\ncrk(L) \le 2r - s_2(r)$ via the binary digit sum $s_2(r)$, strengthened to be tight for $r \in \{0,1,2,3,4,6\}$. Finally, we classify all order-$3$ tensors with $\GR(T) \le 3$ over finite fields, showing that over every finite field $\F_q$ either $\AR_{\F_q}(T) \le \GR(T)$ or $T$ reduces to a single $4 \times 4 \times 4$ exception, and proving the sharp bound $\SR_F(T) \le 4$ over all perfect fields.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Let $F$ be a field with algebraic closure $\overline{F}$, and let $T : F^{a_1} \times \dots \times F^{a_d} \to F$ be an order-$d$ tensor ($d \ge 2$). We consider three rank invariants of $T$, reflecting its algebraic, geometric, and Fourier-analytic structure:
\begin{itemize}[leftmargin=2em]
  \item the \emph{slice rank} $\SR_F(T)$, defined as the least $r$ for which $T$ is a sum of $r$ tensors each factoring as an $F$-linear form in one mode times a $(d-1)$-linear form in the remaining modes;
  \item the \emph{geometric rank} $\GR(T) = \GR_F(T) := \codim_{\A^{a_1 + \dots + a_{d-1}}_{\overline{F}}} Z_T$ of Kopparty, Moshkovitz, and Zuiddam~\cite{KMZ23}, where $Z_T := \{(x_1,\dots,x_{d-1}) \in \prod_{r=1}^{d-1}\A^{a_r}_{\overline{F}} : T(x_1,\dots,x_{d-1},\cdot) \equiv 0\}$ is the zero variety (independent of which mode is contracted by~\cite[Theorem~3.2]{KMZ23});
  \item when $F = \F_q$ is finite, the \emph{analytic rank} $\AR_{\F_q}(T) := (a_1 + \dots + a_{d-1}) - \log_q \#Z_T(\F_q)$ of Gowers and Wolf~\cite{GW11} and Lovett~\cite{Lov19}.
\end{itemize}
These invariants satisfy $\GR(T) \le \SR_{\overline{F}}(T) \le \SR_F(T)$~\cite{KMZ23} and $\AR_{\F_q}(T) \le \SR_{\F_q}(T)$~\cite{Lov19}. Over any perfect field $F$, Derksen~\cite{Der22} introduced the weighted $G$-stable rank $\rk_{G,F}^{\alpha}(T)$ for positive weight vectors $\alpha \in \R_{>0}^d$ and proved that $\rk_{G,F}^{\alpha}(T) = \rk_{G,\overline{F}}^{\alpha}(T)$ is invariant under base-field extension. For uniform weights $\alpha = (1,\dots,1)$, Derksen showed that $\SR_F(T) \le \frac{d}{2}\rk_{G,F}^{(1,\dots,1)}(T) \le \frac{d}{2}\SR_{\overline{F}}(T)$. Over finite fields, Baily and Lampert~\cite{BL25} proved $\AR_{\F_q}(T) \le (d-1)\GR(T)$ for all $d \ge 2$, while Tanaka~\cite{Tan26} (for $d \ge 4$; see also~\cite{TM26}) and Ganz~\cite{Gan26} (for $d = 3$) showed that $\AR_{\F_{q^m}}(T)$ can oscillate along towers of extensions $\F_{q^m}$ rather than converging to $\GR(T)$ as asserted in~\cite[Theorem~4.3]{CY25}.

In our earlier paper~\cite{Tom26a}, we studied these comparisons for order-$3$ tensors. Using a weighted rounding inequality for $G$-stable rank, we improved the bound $\SR_F(T) \le 3\GR(T)$ of Cohen and Moshkovitz~\cite{CM22} to $\SR_F(T) \le \lfloor \frac{5}{2}\GR(T) \rfloor$ over any perfect field $F$, and constructed explicit cyclic-arc simplex $3$-tensors attaining slice-rank stability $3/2$ over number fields and finite fields. We also classified realizable oscillation functions over finite fields and across prime reductions of integral tensors, and established $\AR_{\F_q}(T) \le \GR(T)$ whenever $\GR(T) \le 2$ or when a top component has a dominant projection.

In this paper we extend both directions. Sections~\ref{sec:order-d} and~\ref{sec:weighted} establish sharp worst-case comparisons at arbitrary order $d \ge 2$ among slice rank, weighted $G$-stable rank, and analytic rank, using probabilistic rounding for the upper bounds and explicit cyclic-arc simplex tensors for the lower bounds. Sections~\ref{sec:ncrk}--\ref{sec:higher-q173} study order-$3$ tensors of low rank, bounding slice-rank descent via the non-commutative rank of bounded-rank matrix spaces and bounding analytic rank over a fixed finite field via the top-dimensional components of $Z_T$ and their Frobenius orbits.

\subsection{Main results}

Our first theorem determines the optimal universal constant comparing slice rank to Derksen's weighted $G$-stable rank for all orders $d \ge 2$ and all positive weight vectors $\alpha \in \R_{>0}^d$.

\begin{theorem}\label{thm:weighted-univ}
Let $d \ge 2$ be an integer, let $F$ be a perfect field, and let $\alpha = (\alpha_1,\dots,\alpha_d) \in \R_{>0}^d$. Set
\[
  C(\alpha) := \max\!\left(\max_{1 \le r \le d} \frac{1}{\alpha_r},\;\; \frac{1}{2}\sum_{r=1}^d \frac{1}{\alpha_r}\right).
\]
\begin{enumerate}[label=(\arabic*)]
  \item For every order-$d$ tensor $T \in F^{a_1 \times \dots \times a_d}$,
  \[
    \SR_F(T) \le C(\alpha)\,\rk_{G,F}^{\alpha}(T).
  \]
  \item If $F$ is any finite field $\F_q$ or any number field (in particular $F = \Q$), then this constant is best possible:
  \[
    \sup_{T \neq 0\text{ order }d\text{ over }F} \frac{\SR_F(T)}{\rk_{G,F}^{\alpha}(T)} = C(\alpha).
  \]
\end{enumerate}
\end{theorem}

Minimizing $C(\alpha)\sum_{r=1}^d \alpha_r s_r$ over $\alpha \in \R_{>0}^d$ yields a tight upper bound on the $F$-slice rank of tensors whose $\overline{F}$-decomposition uses $s_r$ slices in mode $r$.

\begin{corollary}\label{cor:asymmetric-descent}
Let $d \ge 2$ and let $F$ be a perfect field. Define $\Phi_d : \R_{\ge 0}^d \to \R_{\ge 0}$ on $s = (s_1,\dots,s_d)$ (after permuting modes so that $s_d = \max_r s_r$) by
\[
  \Phi_d(s_1,\dots,s_d) :=
  \begin{cases}
    \dfrac{1}{2}\!\left(\sum_{r=1}^d \sqrt{s_r}\right)^{\!2} & \text{if } \sqrt{s_d} \le \sum_{r=1}^{d-1}\sqrt{s_r}, \\[10pt]
    s_d + \left(\sum_{r=1}^{d-1}\sqrt{s_r}\right)^{\!2} & \text{if } \sqrt{s_d} > \sum_{r=1}^{d-1}\sqrt{s_r}.
  \end{cases}
\]
\begin{enumerate}[label=(\arabic*)]
  \item If an order-$d$ tensor $T$ over $F$ admits an $\overline{F}$-slice decomposition using $s_r$ slices in mode $r$ for $1 \le r \le d$, then $\SR_F(T) \le \lfloor \Phi_d(s_1,\dots,s_d) \rfloor$.
  \item Let $F$ be any finite field or any number field, and let $v = (v_1,\dots,v_d) \in \R_{\ge 0}^d \setminus \{0\}$. For every $\varepsilon > 0$, there exists a nonzero order-$d$ tensor $T$ over $F$ admitting an $\overline{F}$-slice decomposition with mode counts $(s_1,\dots,s_d)$ such that $\max_r \bigl|s_r/\|s\|_1 - v_r/\|v\|_1\bigr| < \varepsilon$ and $\SR_F(T) > (1-\varepsilon)\,\Phi_d(s_1,\dots,s_d)$.
\end{enumerate}
\end{corollary}

In particular, on the symmetric ray $s_1 = \dots = s_d$, $\Phi_d(s) = \frac{d}{2}\sum_r s_r$ recovers Derksen's factor $d/2$; on a $(d_0, r, r)$ tangent-space cover at $d = 3$, $\Phi_3(d_0, r, r)/(d_0 + r)$ attains its maximum $5/2$ at $d_0/r = 1/4$, which matches~\cite[Theorem~1.1]{Tom26a}.

The sharpness of Theorem~\ref{thm:weighted-univ} and Corollary~\ref{cor:asymmetric-descent} relies on higher-order cyclic-arc simplex tensors. In Section~\ref{sec:order-d} we construct a symmetric explicit family $T_{n, d}$ for all $d \ge 3$ from any cyclic degree-$dn$ Galois extension $(K/F, \sigma)$.

\begin{theorem}\label{thm:order-d}
Fix $d \ge 3$ and $n \ge 1$, and put $C_{d,n} := (2n+1)^{d-1}\lfloor d/2 \rfloor^{(d-2)n+1}$.
\begin{enumerate}[label=(\arabic*)]
  \item Let $F$ be any number field (in particular $F = \Q$) or any finite field $\F_q$, and let $(K/F, \sigma)$ be any cyclic Galois field extension of degree $dn$. The order-$d$ tensor $T_{n,d}$ constructed from $(K/F, \sigma)$ in Section~\ref{sec:order-d} satisfies
  \[
    \SR_F(T_{n,d}) = dn(dn+1), \qquad 2n(dn+1) \le \SR_{\overline{F}}(T_{n,d}) \le dn(2n+1).
  \]
  Consequently, for all $d \ge 2$ and every number field or finite field $F$,
  \[
    c_d(F) := \sup_{T \neq 0\text{ order }d\text{ over }F} \frac{\SR_F(T)}{\SR_{\overline{F}}(T)} = \frac{d}{2}.
  \]
  \item Over $\F_q$ (taking $K = \F_{q^{dn}}$ and $\sigma(a) = a^q$), we have $1 \le \GR(T_{n,d}) \le dn(2n+1)$, and for every $m \ge 1$ with $\gcd(m, dn) = 1$,
  \[
    \AR_{\F_{q^m}}(T_{n,d}) \ge dn(dn+1) - \frac{\log C_{d,n}}{m\log q}.
  \]
  In particular,
  \[
    \liminf_{m \to \infty}\AR_{\F_{q^m}}(T_{n,d}) = \GR(T_{n,d}) \le dn(2n+1), \qquad \limsup_{m \to \infty}\AR_{\F_{q^m}}(T_{n,d}) = dn(dn+1),
  \]
  and therefore
  \[
    \frac{\limsup_{m \to \infty}\AR_{\F_{q^m}}(T_{n,d}) - \liminf_{m \to \infty}\AR_{\F_{q^m}}(T_{n,d})}{\GR(T_{n,d})} \ge \frac{(d-2)n}{2n+1} \xrightarrow{n \to \infty} \frac{d-2}{2}.
  \]
  Moreover, $\sup_{T \neq 0} \AR_{\F_q}(T)/\SR_{\overline{\F}_q}(T) = d/2$ and $\frac{d}{2} \le C_d(q) := \sup_{T \neq 0} \AR_{\F_q}(T)/\GR(T) \le d - 1$.
  \item For any cyclic degree-$dn$ Galois number field $K/\Q$ with generator $\sigma$, the integral order-$d$ tensor $T_{n,d}^{\Z}$ built from $(\cO_K, \sigma)$ satisfies $\AR_{\F_p}(T_{n,d}^{\Z}) \ge dn(dn+1) - \frac{\log C_{d,n}}{\log p}$ for every prime $p \nmid \disc(\cO_K)$ inert in $K/\Q$ (natural density $\varphi(dn)/(dn)$) and $\AR_{\F_p}(T_{n,d}^{\Z}) \le \SR_{\F_p}(T_{n,d}^{\Z}) \le dn(2n+1)$ for every prime $p \nmid \disc(\cO_K)$ splitting completely in $K/\Q$ (natural density $1/(dn)$). Therefore
  \[
    \frac{\limsup_p \AR_{\F_p}(T_{n,d}^{\Z})}{\liminf_p \AR_{\F_p}(T_{n,d}^{\Z})} \ge \frac{dn+1}{2n+1} \xrightarrow{n \to \infty} \frac{d}{2}.
  \]
\end{enumerate}
\end{theorem}

The equality $c_d(\F_q) = d/2$ over finite fields was first proved in~\cite{TM26} by non-constructive averaging over scalar projections of the cyclic-cover construction of~\cite{Tan26,TM26}. Theorem~\ref{thm:order-d} replaces that averaging with an explicit family $T_{n,d}$ valid over every number field $F$ (in particular $F = \Q$) as well as over finite fields, and improves the explicit order-$d$ oscillation amplitude lower bound of~\cite{Tan26} from $(d-3)/2$ to $(d-2)/2$ relative to $\GR$.

\medskip

We turn next to bounded-rank matrix spaces and order-$3$ tensors of geometric rank at most $3$. Throughout Theorems~\ref{thm:ncrk-popcount} and~\ref{thm:gr3-complete}, Proposition~\ref{prop:higher-q173}, and Sections~\ref{sec:ncrk}--\ref{sec:higher-q173}, all fields have arbitrary characteristic (including characteristics $2$ and $3$, and $q = 2$ for finite fields) unless specified otherwise.

Let $L \subseteq \Mat_{c \times b}(F)$ be a linear subspace of matrices over a field $F$, with maximum (commutative) rank $r = \crk(L) := \max_{A \in L \otimes_F \overline{F}} \rank(A)$ over $\overline{F}$. A $(p, q)$-compression of $L \otimes_F \overline{F}$ consists of subspaces $U \subseteq \overline{F}^b$ of codimension $q$ and $W \subseteq (\overline{F}^c)^\vee$ of codimension $p$ such that $W(A(U)) = 0$ for all $A \in L \otimes_F \overline{F}$. By Fortin and Reutenauer~\cite[Theorem~1]{FR04}, the non-commutative rank $\ncrk(L)$ equals the minimal compression size $p + q$. Fortin and Reutenauer~\cite[Corollary~2]{FR04} proved $\ncrk(L) \le 2r$ using Flanders's lemma~\cite{Fla62}, and Derksen and Makam~\cite[Proposition~1.11]{DM18} proved the strict inequality $\ncrk(L) \le 2r - 1$ for $r \ge 1$ while constructing spaces $X(p, 2p+1)$ with $\ncrk/\crk = (2p+1)/(p+1) \to 2$. Our next theorem gives a characteristic-free upper bound in terms of the binary digit sum that is tight for $r \in \{0, 1, 2, 3, 4, 6\}$.

\begin{theorem}\label{thm:ncrk-popcount}
Let $F$ be any field, let $L \subseteq \Mat_{c \times b}(F)$ be a linear subspace of matrices with $r := \crk(L) \ge 0$, and let $s_2(r)$ denote the number of ones in the binary expansion of $r$ ($s_2(0) = 0$).
\begin{enumerate}[label=(\arabic*)]
  \item $\ncrk(L) \le 2r - s_2(r)$.
  \item If $r = 4$, then $\ncrk(L) \le 6$. More generally, with $g(0) := 0$, $g(4) := 6$, and $g(r) := r + g(\lfloor r/2 \rfloor)$ for $r \notin \{0, 4\}$, we have
  \[
    \ncrk(L) \le g(r) = 2r - s_2(r) - \mathbf{1}_{\{\exists\, t \ge 0 :\, 4 \cdot 2^t \le r < 5 \cdot 2^t\}}.
  \]
  This bound is tight in every characteristic for $r = 0, 1, 2, 3, 4, 6$ (where $g(r) = 0, 1, 3, 4, 6, 10$).
  \item If $F$ is perfect and $T \in F^{a \times b \times c}$ satisfies $\max_{x \in \overline{F}^a}\rank M(x) = r$, then $\SR_F(T) \le g(r) \le 2r - s_2(r)$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:ncrk-popcount} is proved in Section~\ref{sec:ncrk} alongside a self-contained characteristic-free proof of the classical classification of matrix spaces of rank at most $2$~\cite{AL80,EH88,dSP15}. Over $\C$, Geng~\cite[Theorem~15]{Gen22} classified all $3$-tensors with $\GR(T) \le 3$ via characteristic-$0$ linear determinantal varieties. In Section~\ref{sec:gr3}, we combine Theorem~\ref{thm:ncrk-popcount} and the classification of matrix spaces of rank at most $2$ with an analysis of the vertex of an elliptic quadric cone (Lemma~\ref{lem:q4m-vertex}) and a characteristic-free point count for ruled cubic surfaces via their double line (Lemma~\ref{lem:ruled-cubic}) to classify $3$-tensors with $\GR(T) \le 3$ over finite fields, determine their analytic rank, and prove sharp slice-rank bounds over perfect fields.

Let $T_2 = B_{\F_{q^2}} : (\F_{q^2} \times \F_{q^2}) \times (\F_{q^2} \times \F_{q^2}) \to \F_{q^2} \times \F_{q^2}$ denote Ganz's $4 \times 4 \times 4$ tensor $B_{\F_{q^2}}((\lambda, \gamma), (u, v)) := (\lambda v,\; \lambda u + \gamma \bar{v})$~\cite[Theorem~B]{Gan26}, where $\bar{v} = v^q$. For any $3$-tensor $T \in \F_q^{a \times b \times c}$ with bilinear map $B : \F_q^a \times \F_q^b \to \F_q^c$, slice matrices $M(x)y = B(x,y)$, and dual slice matrices $N(y)x = B(x,y)$, its \emph{concise core} is the $a_0 \times b_0 \times c_0$ tensor obtained by modding out the three flattening kernels $\ker M \subseteq \F_q^a$, $\ker N \subseteq \F_q^b$, and $(\im B)^\perp \subseteq (\F_q^c)^\vee$ (well-defined up to $\GL_{a_0}(\F_q) \times \GL_{b_0}(\F_q) \times \GL_{c_0}(\F_q)$).

\begin{theorem}\label{thm:gr3-complete}
Let $a, b, c \ge 1$ be arbitrary positive integers.
\begin{enumerate}[label=(\arabic*)]
  \item Let $F$ be any perfect field and let $T \in F^{a \times b \times c}$. If $\GR(T) \le 1$, then $\SR_F(T) = \GR(T)$; if $\GR(T) = 2$, then $\SR_F(T) \le 3$; and if $\GR(T) = 3$, then $\SR_F(T) \le 4$. Each upper bound is sharp in every characteristic.
  \item Let $\F_q$ be any finite field, and let $T \in \F_q^{a \times b \times c}$ satisfy $\GR(T) \le 3$. Then exactly one of the following holds:
  \begin{enumerate}[label=(\alph*)]
    \item $Z_T$ has an $\F_q$-rational top-dimensional irreducible component, $\lim_{m \to \infty}\AR_{\F_{q^m}}(T) = \GR(T)$, and $\AR_{\F_q}(T) \le \GR(T)$ holds with no additive error term; or
    \item $\GR(T) = 3$, $a, b, c \ge 4$, and $T$ is $\GL_a(\F_q) \times \GL_b(\F_q) \times \GL_c(\F_q)$-equivalent to $T_2$ padded with $a - 4$, $b - 4$, and $c - 4$ zero slices in the three modes. In this case, for every $m \ge 1$,
    \[
      \#Z_T(\F_{q^m}) = q^{m(a + b - 8)} \cdot
      \begin{cases}
        3 q^{4m} - 2 q^{2m} & \text{if } m \text{ is odd}, \\
        2 q^{5m} + 3 q^{4m} - 6 q^{3m} + 2 q^{2m} & \text{if } m \text{ is even}.
      \end{cases}
    \]
  \end{enumerate}
  \item Consequently, for every finite field $\F_q$ and every nonzero $T \in \F_q^{a \times b \times c}$ with $\GR(T) \le 3$, the strict inequality $\AR_{\F_q}(T) < \frac{4}{3}\GR(T)$ holds. Over $\F_2$, the bound $\AR_{\F_2}(T) \le \GR(T)$ holds for every $3$-tensor with $\GR(T) \le 3$. Moreover, a $3$-tensor with $\GR(T) \le 3$ over $\F_q$ has an $\F_q$-rational top-dimensional component if and only if its concise core is not $\GL_4(\F_q)^3$-equivalent to $T_2$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:gr3-complete}(1) sharpens both the Cohen--Moshkovitz bound $\SR_F(T) \le 9$~\cite{CM22} and our earlier bound $\SR_F(T) \le 7$~\cite[Theorem~1.1]{Tom26a} at $\GR(T) = 3$ down to the maximum $4$ over any perfect field $F$; in particular, $\SR_F(T)/\GR(T) \le 4/3 < 3/2$ whenever $\GR(T) = 3$. Parts~(2) and~(3) answer both open questions of~\cite[\S11.4, p.~41]{Gan26} in the negative: neither components of codimension $2$ and rank $1$ nor hyperplane orbits of length $3$ occur in format $4 \times b \times c$, or indeed at any format with $\GR(T) \le 3$. They also settle Questions~17.3 and~17.6 of~\cite{Gan26} for $\GR(T) \le 3$.

Finally, in Section~\ref{sec:higher-q173} we push the analysis of analytic rank over a fixed finite field beyond $\GR(T) = 3$ to small formats and block-diagonal determinantal tensors.

\begin{proposition}\label{prop:higher-q173}
Let $\F_q$ be any finite field.
\begin{enumerate}[label=(\arabic*)]
  \item Every $3$-tensor $T \in \F_q^{4 \times b \times c}$ or $T \in \F_q^{5 \times 5 \times 5}$ whose zero variety $Z_T$ has an $\F_q$-rational top-dimensional component satisfies $\AR_{\F_q}(T) \le \GR(T)$.
  \item Every $3$-tensor $T \in \F_2^{5 \times 5 \times c}$ ($c \ge 1$ arbitrary) whose zero variety $Z_T$ has an $\F_2$-rational top-dimensional component satisfies $\AR_{\F_2}(T) \le \GR(T)$.
  \item Let $k \ge 2$, $n \ge 2$, $a \ge n$, and let $A_1,\dots,A_k : \A^a_{\F_q} \to \Mat_{n \times n}$ be $\F_q$-linear maps such that $\det A_1(x) = \dots = \det A_k(x) = F(x)$ for a single nonzero homogeneous degree-$n$ polynomial $F \in \F_q[x_1,\dots,x_a]_n$ with $\corank A_1(x) = 1$ for every $x \in \{F = 0\}(\F_q) \setminus \{0\}$. For $B(x, y) := \diag(A_1(x),\dots,A_k(x)) y$, we have $\#Z_T(\F_q) > q^{a + k - 1}$. Whenever $Y = \{F = 0\}$ produces a top-dimensional component of dimension $a + k - 1$ ($\GR(T) = kn - k + 1$), the strict inequality $\AR_{\F_q}(T) < \GR(T)$ holds.
\end{enumerate}
\end{proposition}

\emph{Organization.} Section~\ref{sec:order-d} constructs the order-$d$ cyclic-arc simplex tensors and proves Theorem~\ref{thm:order-d}; Section~\ref{sec:weighted} proves Theorem~\ref{thm:weighted-univ} and Corollary~\ref{cor:asymmetric-descent} using an asymmetric generalization of the same construction. Section~\ref{sec:ncrk} proves the classification of matrix spaces of rank at most $2$, field-invariance of minimal compressions over perfect fields (Lemma~\ref{lem:ncrk-descent}), and Theorem~\ref{thm:ncrk-popcount}; Section~\ref{sec:gr3} proves Theorem~\ref{thm:gr3-complete}; and Section~\ref{sec:higher-q173} proves Proposition~\ref{prop:higher-q173} and closes with open questions.

\section{Higher-Order Cyclic-Arc Simplex Tensors}\label{sec:order-d}

Fix integers $d \ge 3$ and $n \ge 1$, and set $L_0 := dn$. Let $F$ be a field, let $K/F$ be a cyclic Galois field extension of degree $L_0$, and let $\sigma$ be a generator of $\Gal(K/F) \cong \Z/L_0$. We now construct an explicit order-$d$ tensor $T_{n,d}$ over $F$ from $(K/F, \sigma)$.

For any $(d-1)$-tuple $\mathbf{i} = (i_1,\dots,i_{d-1}) \in \{0,1,\dots,2n\}^{d-1}$, define
\[
  S(\mathbf{i}) := \sum_{r=1}^{d-1} i_r, \qquad Z_0(\mathbf{i}) := \{r \in \{1,\dots,d-1\} : i_r = 0\}, \qquad z(\mathbf{i}) := |Z_0(\mathbf{i})|,
\]
and set $U(\mathbf{i}) := \{1,\dots,d-1\} \setminus Z_0(\mathbf{i})$. Whenever $S(\mathbf{i}) \ge (d-2)n$, the bound $(d-2)n \le (d-1-z(\mathbf{i}))\cdot 2n$ implies $z(\mathbf{i}) \le \lfloor d/2 \rfloor \le d-2 < d-1$, so $U(\mathbf{i})$ is nonempty. Furthermore, if $z(\mathbf{i}) \ge 1$ and $S(\mathbf{i}) \ge (d-2)n$, then $S(\mathbf{i}) \le 2(d-2)n$, so $t(\mathbf{i}) := S(\mathbf{i}) - (d-2)n + 1$ satisfies $1 \le t(\mathbf{i}) \le (d-2)n + 1$.

Define a finite index set $\cI_{d,n} = \cI_A \sqcup \cI_B \sqcup \cI_C$ of monomials, where each $\mu$ is labeled by a $d$-tuple $(i_1(\mu),\dots,i_d(\mu)) \in \{0,\dots,2n\}^d$ satisfying $\sum_{r=1}^d i_r(\mu) \ge dn$:
\begin{enumerate}[leftmargin=2em]
  \item \emph{Family \textup{(A)}:} For every $\mathbf{i} \in \{0,\dots,2n\}^{d-1}$ with $S(\mathbf{i}) \ge dn$, include one monomial $\mu = (\mathrm{A}, \mathbf{i}, 1)$ with tuple $(\mathbf{i}, 0)$ if $z(\mathbf{i}) = 0$, and include $t(\mathbf{i})$ distinct copies $\mu = (\mathrm{A}, \mathbf{i}, \ell)$ ($1 \le \ell \le t(\mathbf{i})$), each with tuple $(\mathbf{i}, 0)$, if $z(\mathbf{i}) \ge 1$.
  \item \emph{Family \textup{(B)}:} For every $\mathbf{j} = (i_1,\dots,i_d) \in \{1,\dots,2n\}^d$ with $i_1 + \dots + i_d = dn$, include one monomial $\mu = (\mathrm{B}, \mathbf{j})$.
  \item \emph{Family \textup{(C)}:} For every $\mathbf{i} \in \{0,\dots,2n\}^{d-1}$ with $(d-2)n \le S(\mathbf{i}) \le dn - 1$ and $z(\mathbf{i}) \ge 1$, and every $i_d \in \{dn - S(\mathbf{i}), \dots, 2n\}$ (a total of $t(\mathbf{i})$ values of $i_d$), include one monomial $\mu = (\mathrm{C}, \mathbf{i}, i_d)$ with tuple $(\mathbf{i}, i_d)$.
\end{enumerate}

In each mode $r \in \{1,\dots,d\}$, allocate $2n$ main coordinates $x_r^{(1)},\dots,x_r^{(2n)} \in K$ together with one dedicated auxiliary coordinate $x_r^{(0,\mu)} \in K$ for each $\mu \in \cI_{d,n}$ having $i_r(\mu) = 0$; each auxiliary coordinate appears in $\mu$ and in no other monomial of $\cI_{d,n}$. Let $R_r := |\{\mu \in \cI_{d,n} : i_r(\mu) = 0\}|$ and $V_r := K^{2n + R_r}$. For each $\mu \in \cI_{d,n}$, define prefix sums $s_r(\mu) := \sum_{u=1}^{r-1} i_u(\mu)$ for $1 \le r \le d+1$ (so $s_1(\mu) = 0$ and $s_{d+1}(\mu) \ge dn$) and mode-$r$ factors
\[
  f_{r,\mu}(x_r) :=
  \begin{cases}
    \sigma^{-s_r(\mu)}(x_r^{(i_r(\mu))}) & \text{if } i_r(\mu) \ge 1, \\
    x_r^{(0,\mu)} & \text{if } i_r(\mu) = 0.
  \end{cases}
\]
Define the $F$-multilinear form $T_{n,d} : V_1 \times \dots \times V_d \to F$ by
\[
  T_{n,d}(x_1,\dots,x_d) := \sum_{\mu \in \cI_{d,n}} \Tr_{K/F}\!\left(\prod_{r=1}^d f_{r,\mu}(x_r)\right).
\]
Since $K/F$ is separable, $\Tr_{K/F} \not\equiv 0$, and the monomial $(\mathrm{A}, (2n,\dots,2n), 1) \in \cI_A$ (as $2(d-1)n \ge dn$ for $d \ge 3$) ensures $T_{n,d} \neq 0$ and hence $\GR_F(T_{n,d}) \ge 1$. At $d = 3$, this coincides with the $3$-tensor $T_n$ of~\cite[\S3]{Tom26a} up to an $F$-linear bijection on the auxiliary coordinates of Family~(C).

\begin{lemma}\label{lem:order-d-sr}
For every field $F$, every $d \ge 3$, $n \ge 1$, and every cyclic degree-$dn$ Galois extension $(K/F, \sigma)$:
\begin{enumerate}[label=(\arabic*)]
  \item $1 \le \GR_F(T_{n,d}) \le \SR_{\overline{F}}(T_{n,d}) \le dn(2n+1)$;
  \item $\SR_F(T_{n,d}) \le dn(dn+1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Fix an $F$-embedding $\tau_0 : K \hookrightarrow \overline{F}$ and set $\tau_m := \tau_0 \circ \sigma^m$ for $m \in \Z/L_0$. Under $K \otimes_F \overline{F} \xrightarrow{\sim} \overline{F}^{\Z/L_0}$, write $u_m := \tau_m(u)$. Then each $\mu \in \cI_{d,n}$ expands into $L_0$ monomials indexed by $m \in \{0,\dots,L_0-1\}$ whose mode-$r$ factor is $(x_r^{(i_r(\mu))})_{m - s_r(\mu)}$ whenever $i_r(\mu) \ge 1$. Consider the coordinate slice set
\[
  \cS := \bigcup_{r=1}^d \bigcup_{i=1}^{2n} \bigl\{(x_r^{(i)})_0,\dots,(x_r^{(i)})_{i-1}\bigr\},
\]
which has cardinality $|\cS| = d \sum_{i=1}^{2n} i = dn(2n+1)$. For any $\mu \in \cI_{d,n}$ and any $m \in \{0,\dots,L_0-1\}$, we have $s_1(\mu) = 0 \le m < L_0 \le s_{d+1}(\mu)$. Let $r_0 \in \{1,\dots,d\}$ be the least index with $s_{r_0+1}(\mu) > m$. Then $s_{r_0}(\mu) \le m < s_{r_0}(\mu) + i_{r_0}(\mu)$, so $i_{r_0}(\mu) \ge 1$ and $0 \le m - s_{r_0}(\mu) < i_{r_0}(\mu)$, whence $(x_{r_0}^{(i_{r_0}(\mu))})_{m - s_{r_0}(\mu)} \in \cS$. Thus $\SR_{\overline{F}}(T_{n,d}) \le dn(2n+1)$, and $1 \le \GR_F(T_{n,d}) \le \SR_{\overline{F}}(T_{n,d})$ follows from~\cite[Theorem~4.1]{KMZ23}.

(2) Write $dn - 1 = 2n q_0 + r_0$ with $q_0 \in \{0,\dots,d-2\}$ and $r_0 \in \{0,\dots,2n-1\}$. Put $a_1 = \dots = a_{q_0} = 2n$, $a_{q_0+1} = r_0$, and $a_{q_0+2} = \dots = a_d = 0$, so $\sum_{r=1}^d a_r = dn - 1$. For every $\mu \in \cI_{d,n}$, $\sum_{r=1}^d i_r(\mu) \ge dn > \sum_{r=1}^d a_r$ implies that some mode $r$ satisfies $i_r(\mu) \ge a_r + 1 \ge 1$. Covering $T_{n,d}$ by the $F$-linear forms in $\{x_r^{(i)} : 1 \le r \le d,\; a_r + 1 \le i \le 2n\}$ uses $dn\sum_{r=1}^d (2n - a_r) = dn(dn+1)$ $F$-slices.
\end{proof}

\begin{proposition}\label{prop:order-d-count}
Let $E$ be a finite field, let $L/E$ be a field extension of degree $L_0 = dn$ with $|L| = Q = |E|^{dn}$, and let $\tau \in \Gal(L/E)$. Let $T_{n,d;L,\tau} : \prod_{r=1}^d L^{2n + R_r} \to E$ be defined by $\cI_{d,n}$ with $(K, F, \sigma)$ replaced by $(L, E, \tau)$, and put $R_{\mathrm{in}} := \sum_{r=1}^{d-1} R_r$. Then the zero set $Z(E) := \{(x_1,\dots,x_{d-1}) : T_{n,d;L,\tau}(x_1,\dots,x_{d-1},\cdot) \equiv 0\}$ satisfies
\[
  \#Z(E) \le C_{d,n}\, Q^{2(d-1)n + R_{\mathrm{in}} - (dn+1)}, \qquad C_{d,n} := (2n+1)^{d-1}\lfloor d/2 \rfloor^{(d-2)n+1}.
\]
\end{proposition}

\begin{proof}
Because $L/E$ is separable, the trace pairing $(a,b) \mapsto \Tr_{L/E}(ab)$ is nondegenerate and satisfies $\Tr_{L/E}(a\,\tau^{-s}(x_d)) = \Tr_{L/E}(\tau^s(a)\,x_d)$. Hence $(x_1,\dots,x_{d-1}) \in Z(E)$ if and only if the following equations hold in the field $L$:
\begin{align}
  &\left(\prod_{r \in U(\mathbf{i})} \tau^{-s_r(\mu)}(x_r^{(i_r)})\right)\left(\prod_{r \in Z_0(\mathbf{i})} x_r^{(0,\mu)}\right) = 0 \qquad \forall \mu = (\mathrm{A},\mathbf{i},\ell) \in \cI_A, \label{eq:ord-d-A} \\
  &\sum_{\mu = (\mathrm{B},(\mathbf{i},k)) \in \cI_B} \prod_{r=1}^{d-1} \tau^{s_d(\mu)-s_r(\mu)}(x_r^{(i_r)}) \nonumber \\
  &\qquad + \sum_{\mu = (\mathrm{C},\mathbf{i},k) \in \cI_C} \left(\prod_{r \in U(\mathbf{i})} \tau^{s_d(\mu)-s_r(\mu)}(x_r^{(i_r)})\right)\left(\prod_{r \in Z_0(\mathbf{i})} \tau^{s_d(\mu)}(x_r^{(0,\mu)})\right) = 0 \label{eq:ord-d-k}
\end{align}
for every $k \in \{1,\dots,2n\}$. Partition $(x_1,\dots,x_{d-1})$ by the support pattern $\mathbf{i}^* = (i_1^*,\dots,i_{d-1}^*) \in \{0,\dots,2n\}^{d-1}$, where $i_r^* := \max(\{0\} \cup \{1 \le i \le 2n : x_r^{(i)} \neq 0\})$, and set $S^* := S(\mathbf{i}^*)$ and $z^* := z(\mathbf{i}^*)$. The number of main-coordinate tuples with pattern $\mathbf{i}^*$ is $\prod_{r : i_r^* \ge 1}(Q-1)Q^{i_r^*-1} \le Q^{S^*}$. Fix any main-coordinate tuple with pattern $\mathbf{i}^*$:
\begin{enumerate}[leftmargin=2em]
  \item \emph{$S^* \le (d-2)n - 1$.} This stratum has at most $Q^{S^*} Q^{R_{\mathrm{in}}} \le Q^{(d-2)n - 1 + R_{\mathrm{in}}} = Q^{2(d-1)n + R_{\mathrm{in}} - dn - 1}$ points.
  \item \emph{$S^* \ge (d-2)n$ and $z^* = 0$.} If $S^* \ge dn$, then~\eqref{eq:ord-d-A} for $\mu = (\mathrm{A},\mathbf{i}^*,1)$ equates a nonzero product in the field $L$ to $0$, which is impossible. If $(d-2)n \le S^* \le dn - 1$, put $k_0 := dn - S^* \in \{1,\dots,2n\}$ and inspect~\eqref{eq:ord-d-k} at $k = k_0$. In the Family~(B) sum, $i_1 + \dots + i_{d-1} = S^*$ with $i_r \le i_r^*$ leaves only the single nonzero term $\mathbf{i} = \mathbf{i}^*$. Every Family~(C) term in~\eqref{eq:ord-d-k} at $k = k_0$ has $z(\mathbf{i}) \ge 1$ and $S(\mathbf{i}) \ge dn - k_0 = S^*$; if $i_r \le i_r^*$ held for all $r$, picking $r_0 \in Z_0(\mathbf{i})$ would give $S(\mathbf{i}) \le S^* - i_{r_0}^* \le S^* - 1 < S^*$, a contradiction. Thus every Family~(C) term vanishes and~\eqref{eq:ord-d-k} fails. Hence this stratum contributes no solutions.
  \item \emph{$S^* \ge (d-2)n$ and $z^* \ge 1$.} We have $1 \le z^* \le \lfloor d/2 \rfloor < d-1$ (so $U(\mathbf{i}^*) \neq \emptyset$) and $1 \le t^* := S^* - (d-2)n + 1 \le (d-2)n + 1$. If $S^* \ge dn$, the $t^*$ equations~\eqref{eq:ord-d-A} for $\mu_\ell = (\mathrm{A},\mathbf{i}^*,\ell)$ ($1 \le \ell \le t^*$) involve pairwise disjoint dedicated $z^*$-tuples $(x_r^{(0,\mu_\ell)})_{r \in Z_0(\mathbf{i}^*)}$ with nonzero coefficients $\prod_{r \in U(\mathbf{i}^*)} \tau^{-s_r}(x_r^{(i_r^*)}) \in L^\times$. If $(d-2)n \le S^* \le dn - 1$, the $t^*$ equations~\eqref{eq:ord-d-k} for $k \in \{dn - S^*,\dots,2n\}$ likewise involve the pairwise disjoint dedicated $z^*$-tuples $(x_r^{(0,\mu_k)})_{r \in Z_0(\mathbf{i}^*)}$ ($\mu_k = (\mathrm{C},\mathbf{i}^*,k)$) with nonzero coefficients in $L^\times$ and no other occurrences in the system. Conditioning on all auxiliary coordinates outside these $t^*$ tuples decouples the $t^*$ equations into $t^*$ independent product equations $\prod_{r \in Z_0(\mathbf{i}^*)} u_{j,r} = b_j$ ($b_j \in L$). For any $b \in L$, the equation $\prod_{r=1}^{z^*} u_r = b$ has $(Q-1)^{z^*-1} \le Q^{z^*-1}$ solutions if $b \neq 0$, and $Q^{z^*} - (Q-1)^{z^*} \le z^* Q^{z^*-1} \le \lfloor d/2 \rfloor Q^{z^*-1}$ solutions if $b = 0$ by Bernoulli's inequality. Therefore stratum $\mathbf{i}^*$ contributes at most
  \[
    Q^{S^*}\bigl(\lfloor d/2 \rfloor Q^{z^*-1}\bigr)^{t^*} Q^{R_{\mathrm{in}} - t^* z^*} = \lfloor d/2 \rfloor^{t^*} Q^{(d-2)n - 1 + R_{\mathrm{in}}} \le \lfloor d/2 \rfloor^{(d-2)n+1} Q^{2(d-1)n + R_{\mathrm{in}} - (dn+1)}
  \]
  solutions.
\end{enumerate}
Summing over all $(2n+1)^{d-1}$ patterns $\mathbf{i}^*$ completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:order-d}]
We start with the finite-field assertions in parts~(1) and~(2). Take $F = \F_q$, $K = \F_{q^{dn}}$, and $\sigma(a) = a^q$. For every $m \ge 1$ with $\gcd(m, dn) = 1$, $L := K \otimes_{\F_q} \F_{q^m} \cong \F_{q^{dnm}}$ has $Q = q^{dnm}$ and $(T_{n,d})_{\F_{q^m}} = T_{n,d;L,\tau}$. Because the ambient input dimension is $dn(2(d-1)n + R_{\mathrm{in}})$, Proposition~\ref{prop:order-d-count} implies
\begin{equation}\label{eq:ord-d-AR}
  \AR_{\F_{q^m}}(T_{n,d}) \ge dn(dn+1) - \frac{\log C_{d,n}}{m\log q}.
\end{equation}
Choose $m \ge 1$ with $\gcd(m, dn) = 1$ and $\frac{\log C_{d,n}}{m\log q} < 1$. By Lovett's bound~\cite[Theorem~1.7]{Lov19},
\[
  \SR_{\F_q}(T_{n,d}) \ge \SR_{\F_{q^m}}(T_{n,d}) \ge \AR_{\F_{q^m}}(T_{n,d}) > dn(dn+1) - 1,
\]
so integrality and Lemma~\ref{lem:order-d-sr}(2) give $\SR_{\F_q}(T_{n,d}) = dn(dn+1)$. Derksen's bound $\frac{2}{d}\SR_{\F_q} \le \SR_{\overline{\F}_q}$~\cite[Theorem~2.5, Corollary~3.7, and Proposition~4.9]{Der22} then shows that $2n(dn+1) \le \SR_{\overline{\F}_q}(T_{n,d}) \le dn(2n+1)$ and $c_d(\F_q) = d/2$. (For $d = 2$, matrix rank is field-invariant and $c_2(F) = 1 = 2/2$.)

In part~(2), since $\AR_{\F_{q^m}}(T_{n,d}) \le \SR_{\F_q}(T_{n,d}) = dn(dn+1)$ for all $m \ge 1$, letting $m \to \infty$ along $\gcd(m, dn) = 1$ in~\eqref{eq:ord-d-AR} establishes $\limsup_{m \to \infty} \AR_{\F_{q^m}}(T_{n,d}) = dn(dn+1)$. For the limit inferior, the Lang--Weil upper bound~\cite[Lemma~1]{LW54} implies $\#Z_T(\F_{q^m}) \ll_T (q^m)^{\dim Z_T}$ for every order-$d$ tensor $T$, hence $\liminf_m \AR_{\F_{q^m}}(T) \ge \GR(T)$. Conversely, let $W$ be a top-dimensional irreducible component of $Z_{T,\overline{\F}_q}$ and let $\F_{q^{m_0}}$ contain the coefficients of a finite generating set of $I(W)$; for every multiple $m = k m_0$, $W$ is geometrically irreducible over $\F_{q^m}$, so the Lang--Weil lower bound~\cite[Theorem~1]{LW54} gives $\#Z_T(\F_{q^m}) \ge \#W(\F_{q^m}) = (1 + O_W(q^{-m/2}))(q^m)^{\dim Z_T}$, whence $\liminf_m \AR_{\F_{q^m}}(T) \le \GR(T)$. Thus $\liminf_m \AR_{\F_{q^m}}(T_{n,d}) = \GR(T_{n,d}) \le dn(2n+1)$, and dividing the oscillation amplitude by $\GR(T_{n,d})$ establishes the lower bound $\frac{(d-2)n}{2n+1}$. Evaluating~\eqref{eq:ord-d-AR} at $m = 1$ (where $\log_q C_{d,n} = O_d(n) = o_d(n^2)$) together with $\AR_{\F_q}(T) \le \SR_{\F_q}(T) \le \frac{d}{2}\SR_{\overline{\F}_q}(T)$ and~\cite[Theorem~2.5(2)]{BL25} proves $\sup \AR_{\F_q}/\SR_{\overline{\F}_q} = d/2$ and $\frac{d}{2} \le C_d(q) \le d - 1$.

For part~(3), Dirichlet's theorem supplies a prime $\ell \equiv 1 \pmod{dn}$, and the unique degree-$dn$ subfield of $\Q(\zeta_\ell)$ is cyclic Galois over $\Q$. Given any cyclic degree-$dn$ Galois number field $K/\Q$ with generator $\sigma$, define the integral tensor $T_{n,d}^{\Z}$ from $(\cO_K, \sigma)$ via $\Tr_{K/\Q}$. By Lemma~\ref{lem:order-d-sr}(1) over $\Q$, we have $1 \le \GR_{\C}(T_{n,d}^{\Z}) \le \SR_{\C}(T_{n,d}^{\Z}) \le dn(2n+1)$. Let $p \nmid \disc(\cO_K)$ be prime, so $\cO_K/p\cO_K$ is \'etale over $\F_p$ and $\Tr_{K/\Q} \bmod p = \Tr_{(\cO_K/p\cO_K)/\F_p}$. If $p$ is inert in $K/\Q$, which occurs with density $\varphi(dn)/(dn)$ by Chebotarev's theorem~\cite{Neu99}, then $L_p := \cO_K/p\cO_K \cong \F_{p^{dn}}$ is a field and $T_{n,d}^{\Z} \bmod p = T_{n,d;L_p,\bar\sigma}$, so Proposition~\ref{prop:order-d-count} gives $\AR_{\F_p}(T_{n,d}^{\Z}) \ge dn(dn+1) - \frac{\log C_{d,n}}{\log p}$. If $p$ splits completely in $K/\Q$, which occurs with density $1/(dn)$, then fixing $\pi_0 : \cO_K \to \cO_K/\fp_0 \cong \F_p$ and setting $\pi_m := \pi_0 \circ \sigma^m$ produces by the Chinese remainder theorem an isomorphism $\cO_K/p\cO_K \xrightarrow{\sim} \F_p^{\Z/(dn)}$ intertwining $\sigma$ with shift, so the cover $\cS$ of Lemma~\ref{lem:order-d-sr}(1) descends to $\F_p$ and $\AR_{\F_p}(T_{n,d}^{\Z}) \le \SR_{\F_p}(T_{n,d}^{\Z}) \le dn(2n+1)$. Since $\liminf_p \AR_{\F_p}(T_{n,d}^{\Z}) = \GR_{\C}(T_{n,d}^{\Z}) \in [1, dn(2n+1)]$ by~\cite[Theorem~8.1]{KMZ23}, part~(3) follows.

Finally, we prove part~(1) over an arbitrary number field $F$. To verify existence of a cyclic degree-$dn$ extension $K/F$, pick a prime $\ell \equiv 1 \pmod{dn}$ with $\ell \nmid \disc(\cO_F)$ and let $K_0 \subset \Q(\zeta_\ell)$ have degree $dn$; then $K_0 \cap F$ is everywhere unramified over $\Q$, so $K_0 \cap F = \Q$ by Minkowski's theorem~\cite{Neu99} and $K := F K_0$ is cyclic of degree $dn$ over $F$. Now let $(K/F, \sigma)$ be any cyclic degree-$dn$ Galois extension, choose an $F$-basis $\{e_1,\dots,e_{dn}\} \subset \cO_K$ of $K/F$, and put $\Lambda := \bigoplus_{j=1}^{dn} \cO_F e_j \subseteq \cO_K$ with finite index $I_0 := [\cO_K : \Lambda]$. In this basis $T_{n,d}$ has coefficients in $\cO_F$. Set $s := \SR_F(T_{n,d})$, fix an $F$-slice decomposition of length $s$, and choose $\Delta_{\mathrm{den}} \in \cO_F \setminus \{0\}$ clearing all denominators of its coefficients and of the matrix of $\sigma$ in $\{e_j\}$. By Chebotarev's theorem for $K/F$, there exists a prime ideal $\fp$ of $\cO_F$ inert in $K/F$, not dividing the ideal $\disc(\cO_K/\cO_F)\cdot I_0 \Delta_{\mathrm{den}}$, with norm $q_\fp := |\cO_F/\fp| > C_{d,n}$. Let $E_\fp := \cO_F/\fp \cong \F_{q_\fp}$. Then the isomorphism $\Lambda \otimes_{\cO_F} E_\fp \xrightarrow{\sim} \cO_K/\fp\cO_K =: L_\fp$ identifies $T_{n,d} \bmod \fp$ with $T_{n,d;L_\fp,\bar\sigma}$. Reducing the $F$-slice decomposition modulo~$\fp$ and applying~\cite[Theorem~1.7]{Lov19} and Proposition~\ref{prop:order-d-count} gives
\[
  s \ge \SR_{E_\fp}(T_{n,d} \bmod \fp) \ge \AR_{E_\fp}(T_{n,d} \bmod \fp) \ge dn(dn+1) - \frac{\log C_{d,n}}{\log q_\fp} > dn(dn+1) - 1,
\]
so $s = dn(dn+1)$ by Lemma~\ref{lem:order-d-sr}(2). As $F$ is perfect, Derksen's bound~\cite{Der22} implies $2n(dn+1) \le \SR_{\overline{F}}(T_{n,d}) \le dn(2n+1)$ and $c_d(F) = d/2$.
\end{proof}

\begin{remark}[Degree-scaling barrier for $C_3(q) \le 2$]
In the proof of $\AR_{\F_q}(B) \le 2\GR(B)$ for bilinear maps $B : \F_q^a \times \F_q^b \to \F_q^c$ in~\cite[\S5]{BL25}, one chooses an irreducible polynomial $p(t) \in \F_q[t]$ of degree $e$ and counts $N_{R_1,R_2}(B)$, the number of pairs $(x(t), y(t)) \in \F_q[t]^a \times \F_q[t]^b$ with $\deg x < R_1 = \lceil \sigma_1 e \rceil$, $\deg y < R_2 = \lceil \sigma_2 e \rceil$ ($\sigma_1 \le \sigma_2$, $\sigma_1 + \sigma_2 < 1$), and $B(x, y) \equiv 0 \pmod{p(t)}$. Subgroup-index scaling gives $N_{R_1,R_2}(B) \ge q^{e(\sigma_1 a + \sigma_2 b - \GR(B) - \varepsilon)}$, while iterating fiber peeling $R_1$ times reduces the first degree bound to $0$ and gives $N_{R_1,R_2}(B) \le |Z_B(\F_q)|^{R_1} q^{b(R_2 - R_1)} = q^{R_1 a + R_2 b - R_1 \AR_{\F_q}(B)}$. Comparing exponents cancels $R_1 a + R_2 b$ identically for every pair $(a, b)$ and implies only $\AR_{\F_q}(B) \le \frac{1}{\min(\sigma_1, \sigma_2)}\GR(B)$, which exceeds $2\GR(B)$. Thus choosing asymmetric polynomial degrees never improves $C_3(q) \le 2$, even on unbalanced formats.
\end{remark}

\section{Weighted \texorpdfstring{$G$}{G}-Stable Rank Rounding and Asymmetric Descent}\label{sec:weighted}

Let $F$ be a perfect field and let $G = \GL_{a_1} \times \dots \times \GL_{a_d}$ act on $F^{a_1 \times \dots \times a_d}$. For $\alpha \in \R_{>0}^d$, Derksen~\cite[Theorems~2.4, 2.5, 4.4 and Corollary~4.2]{Der22} proved that $\rk_{G,F}^{\alpha}(T) = \rk_{G,\overline{F}}^{\alpha}(T)$ and that
\[
  \rk_{G,F}^{\alpha}(T) = \inf_{g \in G(F)} \mathrm{LP}_{\alpha}\bigl(\supp(g \cdot T)\bigr),
\]
where $\mathrm{LP}_{\alpha}(S)$ is the minimum of $\sum_{r=1}^d \alpha_r \sum_{j=1}^{a_r} w_r(j)$ over reals $w_r(j) \ge 0$ satisfying $\sum_{r=1}^d w_r(i_r) \ge 1$ for every $(i_1,\dots,i_d) \in S$.

\begin{proof}[Proof of Theorem~\ref{thm:weighted-univ}]
(1) If $T = 0$, both sides vanish. Assume $T \neq 0$ and fix $\varepsilon > 0$. Choose $g \in G(F)$, with $S := \supp(g \cdot T)$, and reals $w_r(j) \ge 0$ such that $\sum_{r=1}^d w_r(i_r) \ge 1$ for all $(i_1,\dots,i_d) \in S$ and $\sum_{r=1}^d \alpha_r \sum_j w_r(j) < \rk_{G,F}^{\alpha}(T) + \varepsilon$. Truncate to $\tilde{w}_r(j) := \min(w_r(j), 1) \in [0, 1]$, which preserves $\sum_{r=1}^d \tilde{w}_r(i_r) \ge 1$ on $S$, and define the decreasing step function $f_r(u) := |\{j : \tilde{w}_r(j) \ge u\}|$ for $u \in (0, 1]$, so that $\int_0^1 f_r(u)\,du = \sum_j \tilde{w}_r(j) \le \sum_j w_r(j)$.

Put $S_\alpha := \sum_{r=1}^d \alpha_r^{-1}$ and $M_\alpha := \max_r \alpha_r^{-1}$. Permuting modes if necessary, assume $M_\alpha = \alpha_1^{-1}$.
\begin{itemize}[leftmargin=2em]
  \item \emph{Case 1 ($M_\alpha \le \frac{1}{2}S_\alpha$).} Set $a_r := \frac{2}{\alpha_r S_\alpha}$ for $1 \le r \le d$. Then $a_r \in (0, 1]$ and $\sum_{r=1}^d a_r = 2$, so $\max_r a_r \le 1 = \frac{1}{2}\sum_{r=1}^d a_r$. By the joint mixability theorem for uniform distributions~\cite[Theorem~3.1]{WW16}, there exist random variables $U_r \sim \mathrm{Unif}(0, a_r)$ ($1 \le r \le d$) on a probability space $(\Omega, \mathbb{P})$ with $\sum_{r=1}^d U_r = 1$ almost surely and $U_r \in (0, 1)$ almost surely. For almost every $\omega \in \Omega$, the inequality $\sum_r \tilde{w}_r(i_r) \ge 1 = \sum_r U_r(\omega)$ guarantees that the slices with $\tilde{w}_r(j) \ge U_r(\omega)$ cover $g \cdot T$ over $F$, so $\SR_F(T) \le \sum_{r=1}^d f_r(U_r(\omega))$. Taking expectations gives
  \begin{align*}
    \SR_F(T) &\le \sum_{r=1}^d \frac{1}{a_r}\int_0^{a_r} f_r(u)\,du \le \sum_{r=1}^d \frac{1}{a_r}\int_0^1 f_r(u)\,du \\
    &= \frac{S_\alpha}{2}\sum_{r=1}^d \alpha_r \sum_j \tilde{w}_r(j) < C(\alpha)\bigl(\rk_{G,F}^{\alpha}(T) + \varepsilon\bigr).
  \end{align*}
  \item \emph{Case 2 ($M_\alpha > \frac{1}{2}S_\alpha$, i.e., $\alpha_1^{-1} > \sum_{r=2}^d \alpha_r^{-1}$).} Set $a_1 := 1$ and $a_r := \alpha_r^{-1} / \sum_{j=2}^d \alpha_j^{-1} \in (0, 1]$ for $2 \le r \le d$, so $\sum_{r=2}^d a_r = 1$. For $t \in (0, 1)$, put $u_1(t) := t$ and $u_r(t) := a_r(1 - t)$ ($2 \le r \le d$). Then $u_r(t) \in (0, 1)$ and $\sum_{r=1}^d u_r(t) = 1$, so $\SR_F(T) \le \sum_{r=1}^d f_r(u_r(t))$. Integrating over $t \in (0, 1)$ and applying $\sum_{j=2}^d \alpha_j^{-1} < \alpha_1^{-1}$, we obtain
  \begin{align*}
    \SR_F(T) &\le \int_0^1 f_1(u)\,du + \sum_{r=2}^d \frac{1}{a_r}\int_0^{a_r} f_r(u)\,du \\
    &\le \frac{1}{\alpha_1}\cdot \alpha_1 \int_0^1 f_1(u)\,du + \left(\sum_{j=2}^d \frac{1}{\alpha_j}\right)\sum_{r=2}^d \alpha_r \int_0^1 f_r(u)\,du \\
    &\le \frac{1}{\alpha_1}\sum_{r=1}^d \alpha_r \sum_j \tilde{w}_r(j) < C(\alpha)\bigl(\rk_{G,F}^{\alpha}(T) + \varepsilon\bigr).
  \end{align*}
\end{itemize}
Letting $\varepsilon \to 0^+$ proves part~(1).

(2) If $C(\alpha) = M_\alpha = \max_r \alpha_r^{-1}$ (which includes $d = 2$ and the boundary $M_\alpha = \frac{1}{2}S_\alpha$), the rank-$1$ tensor $T = e_1 \otimes \dots \otimes e_1$ has $\SR_F(T) = 1$ and $\rk_{G,F}^{\alpha}(T) = \min_r \alpha_r$~\cite[Corollary~3.3]{Der22}, attaining $C(\alpha)$ identically.

Assume now that $d \ge 3$ and $M_\alpha < \frac{1}{2}S_\alpha$, so $a_r := \frac{2}{\alpha_r S_\alpha} \in (0, 1)$ for every $r \in \{1,\dots,d\}$ with $\sum_{r=1}^d a_r = 2$. Fix $\eta > 0$, and choose positive integers $q_0 \ge 2$ and $p_1,\dots,p_d \in \{1,\dots,q_0 - 1\}$ with $\sum_{r=1}^d p_r = 2 q_0$ such that $|p_r/q_0 - a_r| < \eta$ for all $r$. For any integer $n \ge 1$, put $L_0 := q_0 n$ and $M_r := p_r n \in \{1,\dots,L_0 - 1\}$, so $\sum_{r=1}^d M_r = 2 L_0$ and $L_0 - M_d = (q_0 - p_d)n \ge n \ge 1$. Let $(K/F, \sigma)$ be a cyclic degree-$L_0$ Galois extension; such an extension exists over every finite field and every number field by Dirichlet's and Minkowski's theorems, as in Theorem~\ref{thm:order-d}.

Define the asymmetric cyclic-arc simplex tensor $T_{n,d}^{(\mathbf{p},q_0)}$ by modifying the construction of Section~\ref{sec:order-d}: replace the upper index $2n$ in mode $r$ by $M_r = p_r n$, replace the threshold $(d-2)n$ by $L_0 - M_d$, and replace $dn$ by $L_0$. Explicitly, for $\mathbf{i} \in \prod_{r=1}^{d-1}\{0,\dots,M_r\}$ with $S(\mathbf{i}) \ge L_0 - M_d \ge 1$, we have $z(\mathbf{i}) \le d - 2$ (so $U(\mathbf{i}) \neq \emptyset$) and $1 \le t(\mathbf{i}) := S(\mathbf{i}) - (L_0 - M_d) + 1 \le L_0 + 1$, since $S(\mathbf{i}) \le 2L_0 - M_d$. We form three families of monomials:
\begin{itemize}[leftmargin=2em]
  \item \emph{Family \textup{(A)}:} for every $\mathbf{i}$ with $S(\mathbf{i}) \ge L_0$, include one monomial with tuple $(\mathbf{i}, 0)$ if $z(\mathbf{i}) = 0$, and $t(\mathbf{i})$ distinct copies with tuple $(\mathbf{i}, 0)$ if $z(\mathbf{i}) \ge 1$.
  \item \emph{Family \textup{(B)}:} include one monomial for each $(i_1,\dots,i_d) \in \prod_{r=1}^d \{1,\dots,M_r\}$ with $\sum_{r=1}^d i_r = L_0$.
  \item \emph{Family \textup{(C)}:} for every $\mathbf{i}$ with $L_0 - M_d \le S(\mathbf{i}) \le L_0 - 1$ and $z(\mathbf{i}) \ge 1$, and each $i_d \in \{L_0 - S(\mathbf{i}), \dots, M_d\}$ (a total of $t(\mathbf{i})$ values), include one monomial with tuple $(\mathbf{i}, i_d)$.
\end{itemize}
We allocate a dedicated auxiliary coordinate whenever $i_r(\mu) = 0$ and take the trace sum as in Section~\ref{sec:order-d}. Since $S(M_1,\dots,M_{d-1}) = 2L_0 - M_d > L_0$, Family~(A) is nonempty and $T_{n,d}^{(\mathbf{p},q_0)} \neq 0$.

The arguments of Lemma~\ref{lem:order-d-sr} and Proposition~\ref{prop:order-d-count} transfer verbatim:
\begin{enumerate}[leftmargin=2em]
  \item The $\overline{F}$-slice cover $\cS$ uses $s_r := \sum_{i=1}^{M_r} i = \frac{1}{2}p_r n(p_r n + 1)$ slices in mode $r$. By~\cite[Theorem~2.5, \S3.1, and Proposition~3.6]{Der22},
  \[
    \rk_{G,F}^{\alpha}\bigl(T_{n,d}^{(\mathbf{p},q_0)}\bigr) = \rk_{G,\overline{F}}^{\alpha}\bigl(T_{n,d}^{(\mathbf{p},q_0)}\bigr) \le \sum_{r=1}^d \alpha_r s_r = \frac{n^2}{2}\sum_{r=1}^d \alpha_r p_r^2 + O(n).
  \]
  \item Selecting $b_r \in \{0,\dots,M_r\}$ greedily so that $\sum_{r=1}^d b_r = L_0 - 1$, we cover $T_{n,d}^{(\mathbf{p},q_0)}$ over $F$ with $L_0\sum_{r=1}^d(M_r - b_r) = L_0(L_0 + 1)$ slices.
  \item Over any degree-$L_0$ finite field extension $L/E$ with $|L| = Q = |E|^{L_0}$, we partition by $\mathbf{i}^* \in \prod_{r=1}^{d-1}\{0,\dots,M_r\}$. Each product equation arising in case~(3) of Proposition~\ref{prop:order-d-count} has at most $(d-2)Q^{z^*-1}$ solutions; in the boundary case $d = 3$, we have $z^* = 1 = d - 2$ and $Q^1 - (Q-1)^1 = 1 = (d-2)Q^0$. Hence
  \[
    \#Z(E) \le C'\,Q^{(2L_0 - M_d) + R_{\mathrm{in}} - (L_0 + 1)}, \qquad C' := (d-2)^{L_0+1}\prod_{r=1}^{d-1}(M_r+1).
  \]
  Passing to a coprime extension $\F_{q^m}$ (when $F = \F_q$) or to an inert prime $\fp$ of norm $q_\fp > C'$ (when $F$ is a number field, via Chebotarev's theorem and~\cite[Theorem~1.7]{Lov19}) yields $\SR_F(T_{n,d}^{(\mathbf{p},q_0)}) = L_0(L_0 + 1) = q_0^2 n^2 + q_0 n$.
\end{enumerate}
Dividing and letting $n \to \infty$ gives
\[
  \liminf_{n \to \infty} \frac{\SR_F\bigl(T_{n,d}^{(\mathbf{p},q_0)}\bigr)}{\rk_{G,F}^{\alpha}\bigl(T_{n,d}^{(\mathbf{p},q_0)}\bigr)} \ge \frac{2}{\sum_{r=1}^d \alpha_r (p_r/q_0)^2}.
\]
As $\eta \to 0^+$, $p_r/q_0 \to a_r = 2/(\alpha_r S_\alpha)$ and the right-hand side converges to $\frac{1}{2}S_\alpha = C(\alpha)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:asymmetric-descent}]
(1) Permute modes so $s_1 \le \dots \le s_d$. For every $\alpha \in \R_{>0}^d$, $\rk_{G,F}^{\alpha}(T) \le \sum_{r=1}^d \alpha_r s_r$, so Theorem~\ref{thm:weighted-univ}(1) gives $\SR_F(T) \le C(\alpha)\sum_{r=1}^d \alpha_r s_r$. Put $\beta_r := \alpha_r^{-1} > 0$. If $\sqrt{s_d} \le \sum_{r=1}^{d-1}\sqrt{s_r}$, set $\beta_r := \sqrt{s_r} + \delta$ and let $\delta \to 0^+$; then $\max_r \beta_r \to \sqrt{s_d} \le \frac{1}{2}\sum_r \sqrt{s_r}$, and the bound converges to $\frac{1}{2}(\sum_{r=1}^d \sqrt{s_r})^2$. If $\sqrt{s_d} > R := \sum_{r=1}^{d-1}\sqrt{s_r}$, set $\beta_d := 1$ and $\beta_r := \delta$ (when $R = 0$) or $\beta_r := (\sqrt{s_r} + \delta)/(R + (d-1)\delta)$ (when $R > 0$) for $r < d$; letting $\delta \to 0^+$ yields $s_d + R^2 = \Phi_d(s_1,\dots,s_d)$. Integrality of $\SR_F(T)$ gives $\SR_F(T) \le \lfloor \Phi_d(s_1,\dots,s_d) \rfloor$.

(2) First suppose $d = 2$. Then $\Phi_2(s_1, s_2) = s_1 + s_2$. Choosing nonnegative integers $s_1, s_2$ (not both $0$) with $|s_r/(s_1+s_2) - v_r/\|v\|_1| < \varepsilon$, the identity matrix $I_{s_1+s_2}$ admits an $F$-slice cover with $s_1$ mode-$1$ slices and $s_2$ mode-$2$ slices and satisfies $\SR_F(I_{s_1+s_2}) = s_1 + s_2 = \Phi_2(s_1, s_2)$.

Assume henceforth that $d \ge 3$ and permute modes so $v_1 \le \dots \le v_d$. If $v_1 = \dots = v_{d-1} = 0$, then the identity tensor $I_1$ has a $(0,\dots,0,1)$-cover with $\SR_F(I_1) = 1 = \Phi_d(0,\dots,0,1)$. Assume $R_v := \sum_{r=1}^{d-1}\sqrt{v_r} > 0$.
\begin{itemize}[leftmargin=2em]
  \item \emph{Case 1: $\sqrt{v_d} \le R_v$.} Set $a_r := 2\sqrt{v_r}/(R_v + \sqrt{v_d}) \in [0, 1]$, so $\sum_{r=1}^d a_r = 2$. Because $d \ge 3$ implies $2/d \in (0, 1)$, for small $\delta > 0$ the vector $a(\delta) := (1-\delta)a + \delta(2/d,\dots,2/d)$ lies in $(0, 1)^d$ and sums to $2$. Approximate $a(\delta)$ rationally by $p_r/q_0$ with $p_r \in \{1,\dots,q_0-1\}$ and $\sum_{r=1}^d p_r = 2 q_0$, and set $T := T_{n,d}^{(\mathbf{p},q_0)}$ for large $n$. Its $\overline{F}$-cover has $s_r = \frac{1}{2}p_r n(p_r n + 1)$ proportional to $a(\delta)_r^2$ up to $O(1/n)$. Moreover, $\sum_{r=1}^{d-1} p_r - p_d = 2(q_0 - p_d) \ge 2$ implies $\sum_{r=1}^{d-1}\sqrt{p_r(p_r + 1/n)} > \sum_{r=1}^{d-1} p_r \ge p_d + 2 > \sqrt{p_d(p_d + 1/n)}$, so $\sqrt{s_d} < \sum_{r=1}^{d-1}\sqrt{s_r}$ for every $n \ge 1$. Hence $\Phi_d(s) = \frac{1}{2}(\sum_r \sqrt{s_r})^2 = q_0^2 n^2 + O(n)$ while $\SR_F(T) = q_0^2 n^2 + q_0 n$, so $\SR_F(T)/\Phi_d(s) \to 1$.
  \item \emph{Case 2: $\sqrt{v_d} > R_v$.} Put $v'_d := R_v^2 < v_d$ and $\Delta := v_d - v'_d > 0$. Applying the boundary case to $v' := (v_1,\dots,v_{d-1},v'_d)$ produces $\widetilde{T} := T_{n,d}^{(\mathbf{p},q_0)}$ with $\overline{F}$-slice counts $s'_r = \frac{1}{2}p_r n(p_r n + 1)$ and $\AR_E(\widetilde{T}) \ge L_0(L_0 + 1) - \frac{\log C'}{\log |E|}$ over every coprime extension or inert prime residue field $E$, where $L_0^2 \approx 2 s'_d$. Set $N := \lfloor (\Delta/v'_d) s'_d \rfloor$, let $I_N = \sum_{j=1}^N e_j^{\otimes d}$ be the order-$d$ identity tensor (which admits an $\overline{F}$-slice cover with $N$ slices in mode $d$ and $0$ in modes $1,\dots,d-1$), and put $T := I_N \oplus \widetilde{T}$. Its $\overline{F}$-slice cover has mode counts $s_r = s'_r$ for $r < d$ and $s_d = s'_d + N$, whose normalized direction approaches $v/\|v\|_1$. Over any finite field $E$, $\#Z_{I_1}(E) = |E|^{d-1} - (|E|-1)^{d-1} \le (d-1)|E|^{d-2}$, so $\AR_E(I_N) = N\,\AR_E(I_1) \ge N - \frac{N\log(d-1)}{\log |E|}$. When $F = \F_q$, choose $m$ coprime to $L_0$ with $|E| = q^m > (d-1)^N C'$ and set $E := \F_{q^m}$. When $F$ is a number field, fix a minimal $F$-slice decomposition of $I_N \oplus \widetilde{T}$, clear denominators with $\Delta_{\mathrm{den}} \in \cO_F \setminus \{0\}$ as in Section~\ref{sec:order-d} (with $I_0 := [\cO_K : \Lambda]$), and choose an inert prime ideal $\fp$ not dividing the ideal $\disc(\cO_K/\cO_F) \cdot I_0 \Delta_{\mathrm{den}}$ whose residue field $E := \cO_F/\fp$ satisfies $|E| > (d-1)^N C'$. By additivity of analytic rank under direct sums and Lovett's bound~\cite[Theorem~1.7]{Lov19},
  \[
    \SR_F(I_N \oplus \widetilde{T}) \ge \AR_E(I_N) + \AR_E(\widetilde{T}) \ge N + L_0(L_0+1) - \frac{N\log(d-1) + \log C'}{\log |E|} > N + L_0(L_0+1) - 1.
  \]
  Hence $\SR_F(I_N \oplus \widetilde{T}) \ge N + L_0(L_0+1) = (s_d - s'_d) + 2 s'_d + o(s'_d) = (1 - o(1))\Phi_d(s_1,\dots,s_d)$. \qedhere
\end{itemize}
\end{proof}

\section{Bounded-Rank Matrix Spaces and Non-Commutative Rank}\label{sec:ncrk}

We begin with a self-contained characteristic-free proof of the classification of matrix spaces of bounded rank at most $2$~\cite{AL80,EH88,dSP15}.

\begin{lemma}\label{lem:rank2-class}
Let $\overline{k}$ be an algebraically closed field, let $b, c \ge 1$, and let $\cL \subseteq \Mat_{c \times b}(\overline{k})$ be a linear subspace in which every matrix has rank at most $2$. Then $\cL$ satisfies at least one of the following four conditions:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Type $(2, 0)$:} there is a subspace $V_0 \subseteq \overline{k}^c$ of dimension at most $2$ containing $\im(A)$ for every $A \in \cL$;
  \item \emph{Type $(0, 2)$:} there is a subspace $W_0 \subseteq (\overline{k}^b)^\vee$ of dimension at most $2$ containing the row space of every $A \in \cL$ (equivalently, $W_0^\perp \subseteq \ker(A)$ for all $A \in \cL$);
  \item \emph{Type $(1, 1)$:} there are $1$-dimensional subspaces $\langle v_0 \rangle \subseteq \overline{k}^c$ and $\langle w_0 \rangle \subseteq (\overline{k}^b)^\vee$ such that $A(w_0^\perp) \subseteq \langle v_0 \rangle$ for every $A \in \cL$;
  \item \emph{Primitive $\Alt_3$:} $b, c \ge 3$ and there exist $P \in \GL_c(\overline{k})$ and $Q \in \GL_b(\overline{k})$ such that $P\cL Q$ is contained in (and when $\dim \cL = 3$, equals) the $3$-dimensional space $\Alt_3(\overline{k})$ of $3 \times 3$ alternating matrices
  \[
    \Alt_3(\overline{k}) := \left\{\begin{pmatrix} 0 & u & t \\ -u & 0 & -s \\ -t & s & 0 \end{pmatrix} : u, s, t \in \overline{k}\right\}
  \]
  embedded in the top-left $3 \times 3$ block of $\Mat_{c \times b}(\overline{k})$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $\dim \cL \le 1$, then $\cL$ is of Type $(2, 0)$. If $\dim \cL \ge 2$ and every matrix in $\cL$ has rank at most $1$, then by~\cite[Lemma~11.1]{Gan26} all matrices in $\cL$ share either a $1$-dimensional column space or a $1$-dimensional row space, so $\cL$ is of Type $(2, 0)$ or $(0, 2)$. Assume henceforth that $\cL$ contains a matrix $A$ of rank $2$ and is not of Type $(2, 0)$, $(0, 2)$, or $(1, 1)$; in particular $b, c \ge 3$.

Choose bases of $\overline{k}^c$ and $\overline{k}^b$ in which $A = \bigl(\begin{smallmatrix} I_2 & 0 \\ 0 & 0 \end{smallmatrix}\bigr)$, and write every $B \in \cL$ in block form $B = \bigl(\begin{smallmatrix} P(B) & Q(B) \\ R(B) & S(B) \end{smallmatrix}\bigr)$ with $P(B) \in \Mat_{2 \times 2}$. For every $B \in \cL$, $1 \le i \le c - 2$, and $1 \le j \le b - 2$, the $3 \times 3$ minor of $t A + B$ on rows $\{1, 2, 2 + i\}$ and columns $\{1, 2, 2 + j\}$ vanishes identically in $t$:
\begin{align*}
  0 &\equiv \det \begin{pmatrix} t + p_{11} & p_{12} & q_{1,j} \\ p_{21} & t + p_{22} & q_{2,j} \\ r_{i,1} & r_{i,2} & s_{i,j} \end{pmatrix} \\
    &= t^2 s_{i,j} + t\bigl((p_{11} + p_{22})s_{i,j} - r_{i,1} q_{1,j} - r_{i,2} q_{2,j}\bigr) + \det \begin{pmatrix} p_{11} & p_{12} & q_{1,j} \\ p_{21} & p_{22} & q_{2,j} \\ r_{i,1} & r_{i,2} & s_{i,j} \end{pmatrix}.
\end{align*}
In every characteristic, the coefficient of $t^2$ shows that $S(B) \equiv 0$, and then the coefficient of $t^1$ implies $R(B) Q(B) = 0$ for all $B \in \cL$.

Put $W_Q := \mathrm{span}\{\text{columns of } Q(B) : B \in \cL\} \subseteq \overline{k}^2$ and $W_R := \mathrm{span}\{\text{rows of } R(B) : B \in \cL\} \subseteq (\overline{k}^2)^\vee$. If $W_Q = \{0\}$ (resp.\ $W_R = \{0\}$), then $\cL$ is of Type $(0, 2)$ (resp.\ Type $(2, 0)$), a contradiction. If $\dim W_Q = 1$, apply a basis change $\diag(U, I_{c-2})$ on the left and $\diag(U^{-1}, I_{b-2})$ on the right (preserving $A$) so that $W_Q = \langle e_1 \rangle$, meaning row $2$ of $Q(B)$ vanishes identically. On the nonempty Zariski-open subset $\{B \in \cL : Q(B) \neq 0\}$, the relation $R(B) Q(B) = 0$ implies that column $1$ of $R(B)$ vanishes; hence column $1$ of $R(B)$ vanishes identically on $\cL$. The $t^0$-term of the $3 \times 3$ minor above then simplifies to $p_{21}(B)\,q_{1,j}(B)\,r_{i,2}(B) \equiv 0$ on $\cL$. Since $W_Q \neq \{0\}$ and $W_R \neq \{0\}$, some linear forms $q_{1,j}$ and $r_{i,2}$ are nonzero on $\cL$, and because $\overline{k}[\cL]$ is an integral domain we obtain $p_{21}(B) \equiv 0$. Thus every $B \in \cL$ is supported in row $1$ and column $2$, i.e.\ $B(e_2^\perp) \subseteq \langle e_1 \rangle$, which is Type $(1, 1)$, a contradiction. Symmetrically $\dim W_R \neq 1$.

Therefore $\dim W_Q = \dim W_R = 2$. Moreover, $\rank Q(B) \le 1$ for every $B \in \cL$: if some $B_0 \in \cL$ had $\rank Q(B_0) = 2$, then $\rank Q(B) = 2$ would hold on a nonempty open subset of $\cL$, implying $R(B) = 0$ there and hence $R \equiv 0$, a contradiction. Symmetrically, $\rank R(B) \le 1$ for all $B \in \cL$. By~\cite[Lemma~11.1]{Gan26}, all matrices in $Q(\cL)$ share a $1$-dimensional row space and all matrices in $R(\cL)$ share a $1$-dimensional column space. After basis changes on rows $3,\dots,c$ and columns $3,\dots,b$ (fixing $A$), $\cL$ is supported in the top-left $3 \times 3$ block, with $q(B) = (q_1(B), q_2(B))^T$ and $r(B) = (r_1(B), r_2(B))$ surjective onto $\overline{k}^2$ and satisfying $r(B) q(B) = 0$ for all $B \in \cL$.

Put $\cL_0 := \{B \in \cL : q(B) = 0\}$, and choose $B_1, B_2 \in \cL$ with $q(B_1) = (1, 0)^T$ and $q(B_2) = (0, 1)^T$. For any $C \in \cL_0$ and $s, t \in \overline{k}$, expanding $r(C + s B_1 + t B_2)(s, t)^T \equiv 0$ in $(s, t)$ shows that $r(C) = 0$ and $r(s B_1 + t B_2)(s, t)^T \equiv 0$. Writing $r(s B_1 + t B_2) = (s, t) J$ for a $2 \times 2$ matrix $J$, the identity $v^T J v \equiv 0$ forces $J = \lambda \bigl(\begin{smallmatrix} 0 & -1 \\ 1 & 0 \end{smallmatrix}\bigr)$ in every characteristic, with $\lambda \neq 0$ by surjectivity of $r$. Scaling row $3$ by $\lambda^{-1}$ yields $r(B) = (q_2(B), -q_1(B))$ for every $B \in \cL$.

Expanding the $t^0$-term of the $3 \times 3$ minor along row $3$ now gives
\[
  p_{12}(B)\,q_2(B)^2 + \bigl(p_{11}(B) - p_{22}(B)\bigr) q_1(B) q_2(B) - p_{21}(B)\,q_1(B)^2 \equiv 0 \qquad \forall B \in \cL.
\]
Evaluating this identity on $B = u C + s B_1 + t B_2$ for $C \in \cL_0$ and inspecting the coefficients of $u t^2$, $u s t$, and $u s^2$ shows that $p_{12}(C) = p_{21}(C) = 0$ and $p_{11}(C) = p_{22}(C)$, hence $\cL_0 = \overline{k} \cdot A$. Inspecting the degree-$3$ terms in $(s, t)$ for $B = s B_1 + t B_2$ similarly implies $p_{12}(B_2) = 0$, $p_{21}(B_1) = 0$, $p_{21}(B_2) = (p_{11} - p_{22})(B_1)$, and $p_{12}(B_1) = -(p_{11} - p_{22})(B_2)$. Subtracting multiples of $A$ from $B_1$ and $B_2$ so that $p_{22}(B_1) = p_{11}(B_2) = 0$, and setting $\alpha := p_{11}(B_1)$ and $\beta := p_{22}(B_2)$, we find that every $B(u, s, t) = u A + s B_1 + t B_2 \in \cL$ has top-left $3 \times 3$ block
\[
  B(u, s, t) = \begin{pmatrix} u + \alpha s & \beta s & s \\ \alpha t & u + \beta t & t \\ t & -s & 0 \end{pmatrix}.
\]
Setting $P_0 := \bigl(\begin{smallmatrix} 0 & 1 & 0 \\ -1 & 0 & 0 \\ 0 & 0 & -1 \end{smallmatrix}\bigr)$ and $Q_0 := \bigl(\begin{smallmatrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ -\alpha & -\beta & 1 \end{smallmatrix}\bigr)$, we obtain $P_0 B(u, s, t) Q_0 \in \Alt_3(\overline{k})$. Extending $P_0, Q_0$ by identity blocks completes the proof.
\end{proof}

We next record field-invariance of the minimal compression size over perfect fields.

\begin{lemma}\label{lem:ncrk-descent}
Let $F$ be a perfect field and let $L \subseteq \Mat_{c \times b}(F)$ be an $F$-linear subspace of matrices. Then $L$ admits an $F$-defined $(p^*, q^*)$-compression with $p^* + q^* = \ncrk(L)$. In particular, if $T \in F^{a \times b \times c}$ has slice-matrix space $L = M(F^a)$, then $\SR_F(T) \le \ncrk(L)$.
\end{lemma}

\begin{proof}
For any subspace $U \subseteq \overline{F}^b$, put $W_U := (L(U))^\perp \subseteq (\overline{F}^c)^\vee$ (with $W_{\{0\}} = (\overline{F}^c)^\vee$), and set $f(U) := \dim U + \dim W_U = \dim U + c - \dim L(U)$, so that $\max_U f(U) = b + c - \ncrk(L)$. For any $U_1, U_2 \subseteq \overline{F}^b$, the relations $L(U_1 + U_2) = L(U_1) + L(U_2)$ and $L(U_1 \cap U_2) \subseteq L(U_1) \cap L(U_2)$ imply $f(U_1 + U_2) + f(U_1 \cap U_2) \ge f(U_1) + f(U_2)$. Hence if $U_1$ and $U_2$ both maximize $f$, then so does $U_1 + U_2$. Because $\dim \overline{F}^b = b < \infty$, the sum $U^*$ of all maximizers is a finite sum of maximizers and is therefore the unique maximal maximizer of $f$ (cf.~\cite[Theorem~12.1]{Gan26}; compare~\cite[Corollary~3]{FR04}). Since $L$ is defined over $F$, every $\sigma \in \Gal(\overline{F}/F)$ preserves $f$ and fixes $U^*$. As $F$ is perfect, Galois descent shows that $U^*$ and $W_{U^*} = (L(U^*))^\perp$ are both defined over $F$. This produces an $F$-defined $(c - \dim W_{U^*},\, b - \dim U^*)$-compression of size $\ncrk(L)$, including the boundary cases $p^* = 0$ or $q^* = 0$ where one of the two slice sets is empty. Adapted $F$-bases cover $T$ with $\ncrk(L)$ slices over $F$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ncrk-popcount}]
Replace $L$ by $L_{\overline{F}} := L \otimes_F \overline{F} \subseteq \Mat_{c \times b}(\overline{F})$. If $r = 0$, then $L = \{0\}$ and $\ncrk(L) = 0$. If $r = 1$, either $\dim L_{\overline{F}} = 1$ or~\cite[Lemma~11.1]{Gan26} gives a $(1, 0)$- or $(0, 1)$-compression, so $\ncrk(L) = 1 = 2(1) - s_2(1)$.

Assume $r \ge 2$ and pick $A \in L_{\overline{F}}$ with $\rank(A) = r$. If $b = r$ or $c = r$, then $\ncrk(L) \le r \le g(r)$ trivially. Assume $b, c > r$, choose bases of $\overline{F}^c$ and $\overline{F}^b$ with $A = \bigl(\begin{smallmatrix} I_r & 0 \\ 0 & 0 \end{smallmatrix}\bigr)$, and write every $B \in L_{\overline{F}}$ as $B = \bigl(\begin{smallmatrix} P(B) & Q(B) \\ R(B) & S(B) \end{smallmatrix}\bigr)$ with $P(B) \in \Mat_{r \times r}$. For every $B \in L_{\overline{F}}$, $1 \le i \le c - r$, and $1 \le j \le b - r$, the $(r + 1) \times (r + 1)$ minor of $t A + B$ on rows $\{1,\dots,r, r + i\}$ and columns $\{1,\dots,r, r + j\}$ vanishes identically in $t$:
\[
  0 \equiv \det \begin{pmatrix} t I_r + P(B) & q_j(B) \\ r_i(B) & s_{i,j}(B) \end{pmatrix}.
\]
The $t^r$-coefficient is $s_{i,j}(B)$, so $S(B) \equiv 0$. Substituting $s_{i,j}(B) = 0$, the only permutations in the Leibniz expansion contributing to $t^{r-1}$ are the $r$ transpositions $(k, r + 1)$ ($1 \le k \le r$), each of sign $-1$; hence the $t^{r-1}$-coefficient is $-\sum_{k=1}^r r_{i,k}(B) q_{k,j}(B) = -(R(B) Q(B))_{i,j} = 0$, in every characteristic. Put $r_Q := \crk(Q(L_{\overline{F}}))$ and $r_R := \crk(R(L_{\overline{F}}))$. Picking $B_0$ in the nonempty Zariski-open intersection $\{B : \rank Q(B) = r_Q\} \cap \{B : \rank R(B) = r_R\}$ yields $\im Q(B_0) \subseteq \ker R(B_0) \subseteq \overline{F}^r$, so
\begin{equation}\label{eq:rq-rr}
  r_Q + r_R \le r.
\end{equation}
If $Q(L_{\overline{F}})$ has a $(p_1, q_1)$-compression over $\overline{F}$ with $p_1 + q_1 = \ncrk(Q(L_{\overline{F}}))$, we apply the corresponding basis change to rows $1,\dots,r$ of the full matrix $B$ and to columns $r + 1,\dots,b$. This leaves $P(B)$ and $R(B)$ inside columns $1,\dots,r$ and preserves $S(B) = 0$; we thus obtain a $(p_1, r + q_1)$-compression of $L_{\overline{F}}$. Symmetrically for $R(L_{\overline{F}})$, we obtain
\begin{equation}\label{eq:ncrk-rec}
  \ncrk(L) \le r + \min\bigl(\ncrk(Q(L_{\overline{F}})),\; \ncrk(R(L_{\overline{F}}))\bigr).
\end{equation}

(1) Define $f(0) := 0$ and $f(r) := r + f(\lfloor r/2 \rfloor)$ for $r \ge 1$. For $r = 2m + \varepsilon$ ($\varepsilon \in \{0, 1\}$), $s_2(r) = s_2(m) + \varepsilon$, and induction gives $f(r) = 2r - s_2(r)$. Moreover, $f$ is strictly increasing: $f(2m) = 2m + f(m) < (2m+1) + f(m) = f(2m+1)$, and since $s_2(m+1) \le s_2(m) + 1$,
\[
  f(2m+1) = 4m + 1 - s_2(m) < 4m + 3 - s_2(m) \le 4m + 4 - s_2(m+1) = f(2m+2).
\]
By~\eqref{eq:rq-rr}, $\min(r_Q, r_R) \le \lfloor r/2 \rfloor < r$, so induction via~\eqref{eq:ncrk-rec} establishes $\ncrk(L) \le 2r - s_2(r)$.

(2) Let $r = 4$, and suppose for contradiction that $\ncrk(L) = 7$. By~\eqref{eq:ncrk-rec}, both $\ncrk(Q(L_{\overline{F}})) \ge 3$ and $\ncrk(R(L_{\overline{F}})) \ge 3$. Since $f(0) = 0$ and $f(1) = 1$, part~(1) and~\eqref{eq:rq-rr} force $r_Q = r_R = 2$ and $\ncrk(Q(L_{\overline{F}})) = \ncrk(R(L_{\overline{F}})) = 3$. By Lemma~\ref{lem:rank2-class}, Types $(2, 0)$, $(0, 2)$, and $(1, 1)$ all have $\ncrk \le 2$, so both $Q(L_{\overline{F}})$ and $R(L_{\overline{F}})$ are of Type~4 ($\Alt_3(\overline{F})$). Furthermore, every at most $2$-dimensional subspace $\cS \subseteq \Alt_3(\overline{F})$ has $\ncrk(\cS) \le 2$. Indeed, if $\dim \cS \le 1$ it is of Type $(2, 0)$. If $\cS = \mathrm{span}(X_1, X_2)$ has dimension $2$, pick nonzero $u_1 \in \ker X_1$ and $u_2 \in \ker X_2$ in $\overline{F}^3$; these are linearly independent because the map $\PP(\Alt_3) \to \Gr(2, 3)$, $[X(u,s,t)] \mapsto (s, t, -u)^\perp$, is a bijection. Since every $X \in \Alt_3(\overline{F})$ is alternating ($v^T X v = 0$ in every characteristic), we have $u_1^T X_i u_2 = u_1^T X_i u_1 = u_2^T X_i u_2 = 0$ for $i = 1, 2$, so every $X \in \cS$ maps $\langle u_1, u_2 \rangle$ into the $1$-dimensional subspace $\langle u_1, u_2 \rangle^\perp$, and $\cS$ admits a $(1, 1)$-compression. Therefore both $Q(L_{\overline{F}})$ and $R(L_{\overline{F}})$ have full dimension $3$: $Q(L_{\overline{F}})$ has a $3$-dimensional column space $V_Q \subseteq \overline{F}^4$ whose $2$-planes $\im Q(B)$ ($Q(B) \neq 0$) sweep out all of $\Gr(2, V_Q)$, while $R(L_{\overline{F}})$ has a $3$-dimensional row space $W_R \subseteq (\overline{F}^4)^\vee$ whose annihilator $\ell_R := W_R^\perp \subseteq \overline{F}^4$ is a fixed line contained in $\ker R(B)$ for all $B \in L_{\overline{F}}$. On the nonempty Zariski-open subset $\cU := \{B \in L_{\overline{F}} : \rank Q(B) = \rank R(B) = 2\}$, the relation $R(B) Q(B) = 0$ implies $\im Q(B) = \ker R(B) \supseteq \ell_R$. Choosing a nonzero $v_R \in \ell_R$, every $3 \times 3$ minor of $[Q(B) \mid v_R]$ vanishes on $\cU$ and hence identically on $L_{\overline{F}}$; it follows that $\ell_R \subseteq \im Q(B)$ for every $B$ with $Q(B) \neq 0$, a contradiction. Thus $\ncrk(L) \le 6$ when $r = 4$.

The function $g(r) = f(r) - \mathbf{1}_{\{\exists t \ge 0:\, 4\cdot 2^t \le r < 5\cdot 2^t\}}$ satisfies $g(0) = 0$, $g(4) = 6$, and $g(r) = r + g(\lfloor r/2 \rfloor)$ for $r \notin \{0, 4\}$. It is strictly increasing: for $r = 2m + 1$ ($m \ge 0$), $g(2m+1) = (2m+1) + g(m) > 2m + g(m) \ge g(2m)$ (with equality for $m \neq 2$ and $7 > 6 = g(4)$ at $m = 2$); for $r = 2m + 2$, direct values verify $g(1) < g(2)$, $g(3) < g(4)$, $g(5) < g(6)$, and for $m \ge 3$ induction gives $g(m+1) \ge g(m) + 1$ and hence $g(2m+2) = 2m + 2 + g(m+1) > 2m + 1 + g(m) = g(2m+1)$. Induction via~\eqref{eq:rq-rr} and~\eqref{eq:ncrk-rec} proves $\ncrk(L) \le g(r)$.

Tightness in every characteristic is witnessed by $0$ ($r = 0$), $E_{11}$ ($r = 1$), $\Alt_3$ ($r = 2$, whose $2 \times 2$ blow-up~\cite[Example~1.6]{DM18} has rank $6$ over any field), $\Alt_3 \oplus E_{11}$ ($r = 3$, with $\ncrk = 4$ by additivity of $\crk$ and $\ncrk$ under direct sums), $\Alt_3 \oplus \Alt_3$ ($r = 4$, $\ncrk = 6$), and $X(2, 5) : F^5 \to \Hom(\Lambda^2 F^5, \Lambda^3 F^5)$ ($r = 6$, $\ncrk = 10$). For $X(2, 5)$, exactness in characteristic $0$ is~\cite[Theorem~1.15]{DM18}. To extend this to arbitrary characteristic, observe that Landsberg's $30 \times 30$ integral Toeplitz blow-up $B_{30} := \sum_{j=-2}^2 L_{e_{j+3}} \otimes S_j$ shifts the weight $w(e_i \wedge e_j \otimes f_c) := i + j + c \in \{4,\dots,12\}$ by $+3$, splitting $B_{30}$ into nine diagonal integer blocks of sizes $1, 2, 4, 5, 6, 5, 4, 2, 1$ symmetric under $w \leftrightarrow 16 - w$. Exact integer computation in the ancillary Python script (Remark~\ref{rem:cross-checks}) verifies that each of the five distinct blocks has determinant $\pm 1$, so $\det_{\Z}(B_{30}) = +1$. Hence $B_{30}$ is invertible over every field, which implies $3p + 3q \ge 30$ and $\ncrk = 10$.

(3) Immediate from Lemma~\ref{lem:ncrk-descent} and part~(2).
\end{proof}

\section{Classification and Fixed-\texorpdfstring{$q$}{q} Bounds for Geometric Rank at Most 3}\label{sec:gr3}

For a $3$-tensor $T \in F^{a \times b \times c}$ with zero variety $Z_T \subseteq \A^a_{\overline{F}} \times \A^b_{\overline{F}}$ and a top-dimensional irreducible component $C \subseteq Z_T$ over $\overline{F}$, put $Y_X := \overline{\pi_X(C)} \subseteq \A^a_{\overline{F}}$, $Y_Y := \overline{\pi_Y(C)} \subseteq \A^b_{\overline{F}}$, $d_X := \codim_{\A^a}(Y_X)$, $r_X := \GR(T) - d_X$, $d_Y := \codim_{\A^b}(Y_Y)$, and $r_Y := \GR(T) - d_Y$. We call a top-dimensional component of $Z_T$ (or of $Z_{xz}, Z_{yz}$) a \emph{linear-product component} if it is a product of two linear subspaces $U \times W$. When $F = \F_q$ and $C$ is $\F_q$-rational, Proposition~6.1(1) of~\cite{Tom26a} shows that $\rank M(x) \le r_X$ on $Y_X$, $\rank N(y) \le r_Y$ on $Y_Y$, and
\begin{equation}\label{eq:proj-lb}
  \#Z_T(\F_q) \ge \max\!\Bigl(\#Y_X(\F_q)\,q^{b - r_X},\;\; \#Y_Y(\F_q)\,q^{a - r_Y}\Bigr).
\end{equation}

\begin{lemma}\label{lem:codim-sum}
Let $T \in F^{a \times b \times c}$ have $\GR(T) = g \ge 1$, and let $C \subseteq Z_T$ be any top-dimensional irreducible component over $\overline{F}$. Then $d_X + d_Y \le g$. Moreover, if $d_X + d_Y = g$, then $Y_X$ and $Y_Y$ are both linear subspaces over $\overline{F}$ and $C = Y_X \times Y_Y$; when $F = \F_q$ is finite, this implies $\AR_{\F_q}(T) \le \GR(T)$.
\end{lemma}

\begin{proof}
The generic fiber $\pi_X^{-1}(x) \cap C \subseteq \ker M(x)$ over $x \in Y_X$ has dimension $(a + b - g) - (a - d_X) = b - r_X$, so $\rank M(x) \le r_X$ everywhere on $Y_X$. We cannot have $\rank M(x) \le r_X - 1$ identically on $Y_X$, else $\{(x,y) : x \in Y_X,\, y \in \ker M(x)\}$ would have dimension at least $a + b - g + 1 > \dim Z_T$. Hence $Y_X^\circ := \{x \in Y_X : \rank M(x) = r_X\}$ is nonempty Zariski-open in $Y_X$, and $C \cap \pi_X^{-1}(Y_X^\circ)$ is dense in $C$ and contained in the irreducible kernel bundle $K(Y_X) := \overline{\{(x,y) : x \in Y_X^\circ,\, y \in \ker M(x)\}}$ of dimension $a + b - g = \dim C$; it follows that $C = K(Y_X)$ (and symmetrically $C = K_Y(Y_Y)$). For any $x \in Y_X^\circ$, the linear subspace $\ker M(x)$ of dimension $b - r_X$ lies in the irreducible variety $Y_Y$ of dimension $b - d_Y$, whence $d_X + d_Y \le g$. If $d_X + d_Y = g$, then $\dim \ker M(x) = \dim Y_Y$, so irreducibility implies $Y_Y = \ker M(x)$ for all $x \in Y_X^\circ$. Thus $Y_Y$ is a single linear subspace, $Y_X \times Y_Y \subseteq Z_T$ by density, and symmetrically $Y_X$ is linear; comparing dimensions yields $C = Y_X \times Y_Y$. Over $\F_q$, \cite[Theorem~12.1]{Gan26} then implies $\AR_{\F_q}(T) \le \GR(T)$.
\end{proof}

\begin{lemma}\label{lem:q4m-vertex}
Let $\F_q$ be any finite field, let $T \in \F_q^{a \times b \times c}$ have $\GR(T) = 3$, and suppose $Y_Y = \{Q(y) = 0\} \subseteq \A^b$ is the cone over a smooth elliptic quadric surface in $\PP^3_{\F_q}$, namely $Q(y) = Q_4^-(y_1,y_2,y_3,y_4) = f(y_1,y_2) + y_3 y_4$ in suitable $\F_q$-coordinates (with $f$ an anisotropic binary quadratic form over $\F_q$) and vertex $V := \{y_1 = y_2 = y_3 = y_4 = 0\}$ of dimension $b - 4 \ge 0$, with $\rank N(y) \le 2$ on $Y_Y$. Then either $\rank N(y) \le 3$ for every $y \in \A^b$, or $V \subseteq \ker N$. In either case, $\#Z_T(\F_q) \ge q^{a + b - 3}$.
\end{lemma}

\begin{proof}
If $b = 4$, then $V = \{0\} \subseteq \ker N$ holds trivially. Assume $b \ge 5$, and suppose $v \in V(\F_q) \setminus \{0\}$ has $N(v) \neq 0$, so $\rank N(v) \in \{1, 2\}$. Because $Q(t v + w) = Q(w)$ is independent of $t$, every $3 \times 3$ minor of $t N(v) + N(w)$ vanishes on $\{Q(w) = 0\}$, so the geometrically irreducible polynomial $Q(w) \in \F_q[w]$ divides every coefficient $c_k(w) \in \F_q[w]$ of $t^k$ in $\F_q[w]$.

Observe that $Q(w)$ cannot be written as $L_1(w) L_2(w) + L_3(w) L_4(w)$ for $\F_q$-linear forms $L_1,\dots,L_4$ on $\F_q^b$. Restricting to $\{w_5 = \dots = w_b = 0\} \cong \F_q^4$ would yield a subspace $U := \{\bar{L}_1 = \bar{L}_3 = 0\} \subseteq \F_q^4$ of dimension at least $2$ on which $Q_4^-$ vanishes identically. However, $U \cap \{y_3 = 0\} \neq \{0\}$ and anisotropy of $f$ imply $e_4 \in U$, while symmetrically $U \cap \{y_4 = 0\} \neq \{0\}$ implies $e_3 \in U$, contradicting $Q_4^-(e_3 + e_4) = 1 \neq 0$.

If $\rank N(v) = 1$, choose $\F_q$-bases with $N(v) = E_{1,1}$ and let $\widetilde{N}(w)$ be the bottom-right $(c-1) \times (a-1)$ block of $N(w)$. Every $2 \times 2$ minor of $\widetilde{N}(w)$ is the $t^1$-coefficient of a $3 \times 3$ minor of $t N(v) + N(w)$, hence an $\F_q$-scalar multiple of $Q(w)$, and therefore vanishes identically. Thus $\rank \widetilde{N}(w) \le 1$, and adjoining one row and one column implies $\rank N(w) \le 3$ for every $w \in \A^b$.

If $\rank N(v) = 2$, choose $\F_q$-bases with $N(v) = \bigl(\begin{smallmatrix} I_2 & 0 \\ 0 & 0 \end{smallmatrix}\bigr)$ and write $N(w) = \bigl(\begin{smallmatrix} P(w) & Q_0(w) \\ R_0(w) & S_0(w) \end{smallmatrix}\bigr)$. The $t^2$-coefficient of each $(1,2,2+i; 1,2,2+j)$ minor is $s_{i,j}(w)$, which has degree $1$ and is divisible by $Q(w)$, so $S_0(w) \equiv 0$; the $t^1$-coefficient is $-(r_{i,1} q_{1,j} + r_{i,2} q_{2,j})$, which is divisible by $Q(w)$ in $\F_q[w]$, so $R_0(w) Q_0(w) \equiv 0$. Set $W_Q := \mathrm{span}\{\text{columns of } Q_0(w)\}$ and $W_R := \mathrm{span}\{\text{rows of } R_0(w)\}$. If $W_Q = \{0\}$ or $W_R = \{0\}$, then $\rank N(w) \le 2$ everywhere, contradicting $\GR(T) = 3$. If $\dim W_Q = 1$, conjugating on the top-left $2 \times 2$ block annihilates row $2$ of $Q_0$ and column $1$ of $R_0$, making the $t^0$-term of the $3 \times 3$ minor equal to $p_{21}(w) q_{1,j}(w) r_{i,2}(w)$; since the irreducible quadric $Q(w)$ cannot divide a nonzero product of linear forms, we obtain $p_{21} \equiv 0$ and $\rank N(w) \le 2$ everywhere, which is a contradiction. Symmetrically $\dim W_R \neq 1$. Hence $\dim W_Q = \dim W_R = 2$, so $\dim Q_0(\overline{\F}_q^b) \ge 2$ and $\dim R_0(\overline{\F}_q^b) \ge 2$, and the identity $R_0 Q_0 \equiv 0$ ensures $\rank Q_0(w) \le 1$ and $\rank R_0(w) \le 1$ everywhere. By~\cite[Lemma~11.1]{Gan26}, all $Q_0(w)$ share a $1$-dimensional row space and all $R_0(w)$ share a $1$-dimensional column space, so $N(\A^b)$ lies in a $3 \times 3$ block and $\rank N(w) \le 3$ everywhere.

If $\rank N(y) \le 3$ everywhere, then $\#Z_T(\F_q) = \sum_{y \in \F_q^b} q^{a - \rank N(y)} \ge q^{a + b - 3}$. If $V \subseteq \ker N$, then the $q^{b-4}$ points of $V(\F_q)$ contribute $q^a$ each and the $(q^3 - q^2 + q - 1)q^{b-4}$ points of $Y_Y(\F_q) \setminus V(\F_q)$ contribute at least $q^{a-2}$ each; therefore
\[
  \#Z_T(\F_q) \ge q^{b-4}\,q^a + (q^3 - q^2 + q - 1) q^{b-4}\,q^{a-2} = q^{a+b-3} + (q-1) q^{a+b-6} > q^{a+b-3}. \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:ruled-cubic}
Let $\F_q$ be any finite field, and let $\overline{Y} = \{H(y_1,y_2,y_3,y_4) = 0\} \subset \PP^3_{\F_q}$ be a geometrically irreducible cubic surface defined over $\F_q$ containing an irreducible $1$-dimensional family of lines $\Gamma \subset \Gr(2, 4)$ whose generic pairs $\overline{L}_{t_1}, \overline{L}_{t_2} \in \Gamma$ are disjoint. Then $\Sing(\overline{Y})$ has a unique $1$-dimensional irreducible component, which is a line $D \subset \overline{Y}$ defined over $\F_q$, and the affine cone $Y = \{H = 0\} \subset \A^4_{\F_q}$ satisfies $\#Y(\F_q) \in \{q^3,\; q^3 + q^2 - q\}$.
\end{lemma}

\begin{proof}
Since $H$ is irreducible of degree $3$ over $\overline{\F}_q$, its four partial derivatives cannot all vanish identically (that would require $H = G^p$, impossible for $p \neq 3$ and reducible for $p = 3$), so $\dim \Sing(\overline{Y}) \le 1$.

Pick any smooth point $t_0 \in \Gamma^{\mathrm{sm}}$ of the reduced curve $\Gamma$ representing a line $\overline{L}_0 \subset \overline{Y}$, and choose $\overline{\F}_q$-coordinates so that $\overline{L}_0 = \{y_3 = y_4 = 0\}$. Then $H = y_3 Q_3(y_1, y_2) + y_4 Q_4(y_1, y_2) + R(y_1,y_2,y_3,y_4)$ where $Q_3, Q_4 \in \overline{\F}_q[y_1,y_2]_2$ and every term of $R$ has degree at least $2$ in $(y_3, y_4)$. A nonzero tangent vector in $T_{t_0}\Gamma \subseteq T_{\overline{L}_0}\Gr(2, 4)$ defines a first-order deformation $\{y_3 = \varepsilon\alpha(y_1,y_2),\; y_4 = \varepsilon\beta(y_1,y_2)\}$ ($\alpha, \beta \in \overline{\F}_q[y_1,y_2]_1$, not both zero) lying inside the reduced hypersurface $\overline{Y}$, so $H(y_1,y_2,\varepsilon\alpha,\varepsilon\beta) \equiv 0 \pmod{\varepsilon^2}$ implies $\alpha Q_3 + \beta Q_4 \equiv 0$ in $\overline{\F}_q[y_1,y_2]$. Thus $Q_3$ and $Q_4$ share a common root $p_0 \in \overline{L}_0$: this is immediate if $Q_3 \equiv 0$, $Q_4 \equiv 0$, or $\alpha$ and $\beta$ are proportional, while if $\alpha$ and $\beta$ are coprime then $Q_3 = \beta L$ and $Q_4 = -\alpha L$ for some linear form $L$. On $\{y_3 = y_4 = 0\}$, $\partial_{y_1} H = \partial_{y_2} H = 0$, $\partial_{y_3} H = Q_3$, and $\partial_{y_4} H = Q_4$, so $p_0 \in \overline{L}_0 \cap \Sing(\overline{Y})$. If $\Sing(\overline{Y}) = \{q_1,\dots,q_m\}$ were finite, the closed cover $\Gamma^{\mathrm{sm}} = \bigcup_i \{t \in \Gamma^{\mathrm{sm}} : q_i \in \overline{L}_t\}$ would imply that all $\overline{L}_t$ pass through a single point $q_i$, contradicting generic disjointness. Thus $\Sing(\overline{Y})$ contains an irreducible curve $S \subset \overline{Y}$.

For any two distinct points $p, q \in S$, expanding $H(u p + v q) = c_0 u^3 + c_1 u^2 v + c_2 u v^2 + c_3 v^3$ yields $c_0 = H(p) = 0$, $c_3 = H(q) = 0$, $c_1 = \sum_i q_i \partial_{y_i} H(p) = 0$, and $c_2 = \sum_i p_i \partial_{y_i} H(q) = 0$ (with no division by $2$ or $3$), so $\overline{pq} \subset \overline{Y}$. Suppose $S$ is not a line, and consider its secant variety $\mathrm{Sec}(S) \subseteq \overline{Y}$. If $S$ is planar, then $\mathrm{Sec}(S)$ is a plane inside $\overline{Y}$, contradicting the irreducibility of $\overline{Y}$. If $S$ is non-degenerate in $\PP^3$, then $\dim \mathrm{Sec}(S) = 2$ would make $\overline{Y} = \mathrm{Sec}(S)$ a cone with vertex at every point $p \in S$, which implies $\overline{Y} = \PP^3$ and is again impossible. Hence $S$ is a line $D \subset \overline{Y}$, and the same secant argument shows that $D$ is the unique line in $\Sing(\overline{Y})$. Therefore $D$ is $\Gal(\overline{\F}_q/\F_q)$-invariant and defined over $\F_q$.

Choose $\F_q$-coordinates so $D = \{y_3 = y_4 = 0\}$. Because $\partial_{y_3} H|_D = \partial_{y_4} H|_D \equiv 0$, every monomial of $H$ has degree at least $2$ in $(y_3, y_4)$, so $H = y_1 Q_1(y_3, y_4) + y_2 Q_2(y_3, y_4) + C_3(y_3, y_4)$ with $Q_1, Q_2 \in \F_q[y_3,y_4]_2$ and $C_3 \in \F_q[y_3,y_4]_3$. If $Q_1, Q_2$ were linearly dependent over $\F_q$, an $\F_q$-linear change in $(y_1, y_2)$ would give $H = y_1 Q_1 + C_3$, making $\overline{Y}$ a cone with vertex $v = [0:1:0:0]$ over the geometrically irreducible plane cubic $E = \{y_1 Q_1 + C_3 = 0\} \subset \PP^2$; any line in $\overline{Y}$ avoiding $v$ would project onto a line inside $E$ (contradicting irreducibility), so every line in $\overline{Y}$ would pass through $v$, contradicting generic disjointness. Hence $Q_1, Q_2$ are linearly independent over $\F_q$ and share at most $m \le 1$ common root in $\PP^1(\F_q)$. If $m = 1$ with common root $[a:b]$, then $C_3(a, b) \neq 0$, else $b y_3 - a y_4$ would divide $H$. Counting solutions $(y_1, y_2) \in \F_q^2$ for each $(y_3, y_4) \in \F_q^2$ produces $\#Y(\F_q) = q^2 + (q + 1 - m)(q - 1)q$, which equals $q^3 + q^2 - q$ if $m = 0$ and $q^3$ if $m = 1$.
\end{proof}

We now classify non-convergent $4 \times b \times c$ tensors over $\F_q$, which also enters the arbitrary-format classification.

\begin{proposition}\label{prop:4bc-unique}
Let $\F_q$ be any finite field, let $b, c \ge 1$, and let $T \in \F_q^{4 \times b \times c}$ be a $3$-tensor whose zero variety $Z_T$ has no $\F_q$-rational top-dimensional irreducible component. Then $b, c \ge 4$, $\GR(T) = 3$, $\dim M(\A^4) = 4$, and $T$ is $\GL_4(\F_q) \times \GL_b(\F_q) \times \GL_c(\F_q)$-equivalent to $T_2$ padded with $b - 4$ zero columns and $c - 4$ zero rows.
\end{proposition}

\begin{proof}
By~\cite[Corollary~11.4, Theorem~11.3, Proposition~11.8, and Theorem~12.1]{Gan26}, non-convergence implies that $b, c \ge 4$, $\GR(T) = 3$, the generic rank satisfies $R \ge 4$, and $\dim M(\A^4) = 4$ (otherwise $\ker M \neq \{0\}$, so $T$ reduces to a $3 \times b \times c$ tensor and converges). Moreover, none of $Z_T, Z_{xz}, Z_{yz}$ has a linear-product component, and every top component $K(Y)$ satisfies either (1) $Y$ is a hyperplane through $0$ with $r(Y) = 2$ and Frobenius orbit length $\ell \in \{2, 3\}$, or (2) $\codim Y = 2$ and $r(Y) = 1$.

Case~(2) cannot occur: by $\Gm^2$-invariance~\cite[\S3.3]{Gan26}, $Y$ is a cone, and by injectivity of $M$ its projectivization $\overline{Y} \subset \PP^3$ maps isomorphically onto an irreducible curve of degree $D$ in $\Seg(\PP^{c-1} \times \PP^{b-1})$. If $D = 1$, then $Y$ is a linear $2$-plane, and~\cite[Lemma~11.1]{Gan26} produces a linear-product component in $Z_T$ or $Z_{xz}$, contradicting~\cite[Theorem~12.1]{Gan26}. Hence $D \ge 2$, and the Frobenius orbit of $\overline{Y}$ has length $\ell \ge 2$. No irreducible form divides every $2 \times 2$ minor of $M(x)$ (else $\GR(T) \le 2$), so picking a nonzero $2 \times 2$ minor and a generic $\overline{\F}_q$-linear combination of minors yields two coprime quadrics vanishing on $\ell$ distinct conjugates of $\overline{Y}$. By B\'ezout's theorem in $\PP^3$, we have $\ell D \le 4$, which forces $\ell = D = 2$: $\overline{Y}$ is an irreducible plane conic lying in a hyperplane $H := \mathrm{span}(Y) \subset \A^4$. Over $\overline{\F}_q$ in every characteristic, every irreducible plane conic is smooth ($\cong \PP^1$), so its embedding in $\Seg(\PP^{c-1} \times \PP^{b-1})$ has bidegree $(2, 0)$, $(0, 2)$, or $(1, 1)$. Bidegrees $(2, 0)$ and $(0, 2)$ imply $r(H) = 1$ and hence $\GR(T) \le 2$, a contradiction. Bidegree $(1, 1)$ implies that $M(H)$ has a fixed $2$-dimensional row space $W_0$ and yields the linear-product component $H \times W_0^\perp \subseteq Z_T$, contradicting~\cite[Theorem~12.1]{Gan26}.

Thus Case~(1) holds. Let $H_0, H_1 = \varphi(H_0), \dots, H_{\ell-1}$ ($\ell \in \{2, 3\}$) be the Frobenius orbit of a minimizing hyperplane ($r(H_0) = 2$). By injectivity of $M$, $\dim M(H_i) = 3$ and $\dim M(H_0 \cap H_1) = 2$. Apply Lemma~\ref{lem:rank2-class} to $\cL_0 := M(H_0)$: Types $(2, 0)$ and $(0, 2)$ produce linear-product components, contradicting~\cite[Theorem~12.1]{Gan26}. If $\cL_0$ is of Type~4 ($\Alt_3$) with $3$-dimensional column space $V_0 \subseteq \overline{\F}_q^c$, then $M(H_1)$ has column space $V_1 = \varphi(V_0)$. If $V_0 = V_1$, then $\im M(\A^4) \subseteq V_0$ implies $R \le 3$, a contradiction. If $V_0 \neq V_1$, then $\dim(V_0 \cap V_1) \le 2$, and the bijection $\PP(\Alt_3) \to \Gr(2, V_0)$ allows at most a $1$-dimensional subspace of $\cL_0$ to map into $V_0 \cap V_1$, contradicting $\dim M(H_0 \cap H_1) = 2$.

Hence $\cL_0$ is of Type $(1, 1)$, with a pair $(\langle v_0 \rangle, \langle w_0 \rangle)$ satisfying $M(H_0)(w_0^\perp) \subseteq \langle v_0 \rangle$. We observe that \emph{any matrix space $\cL \subseteq \Mat_{c \times b}(\overline{k})$ not of Type $(2, 0)$ or $(0, 2)$ admits at most one Type-$(1, 1)$ pair $(\langle v \rangle, \langle w \rangle)$}: if $(\langle v' \rangle, \langle w' \rangle)$ were a distinct second pair, then $\langle w' \rangle \neq \langle w \rangle$ would give $w^\perp + (w')^\perp = \overline{k}^b$ and $\im(A) \subseteq \langle v, v' \rangle$ for all $A \in \cL$ (Type $(2, 0)$), whereas $\langle w' \rangle = \langle w \rangle$ and $\langle v' \rangle \neq \langle v \rangle$ would give $A(w^\perp) \subseteq \langle v \rangle \cap \langle v' \rangle = \{0\}$ (Type $(0, 2)$). By uniqueness, $\varphi^\ell(\cL_0) = \cL_0$ implies $\varphi^\ell(\langle v_0 \rangle) = \langle v_0 \rangle$ and $\varphi^\ell(\langle w_0 \rangle) = \langle w_0 \rangle$, so $\langle v_0 \rangle$ and $\langle w_0 \rangle$ are defined over $\F_{q^\ell}$~\cite[Lemma~3.6]{Gan26}, and $\langle v_i \rangle := \varphi^i(\langle v_0 \rangle)$, $\langle w_i \rangle := \varphi^i(\langle w_0 \rangle)$ give the unique pair of $M(H_i)$. If $\langle v_0 \rangle = \langle v_1 \rangle$, then $M(\A^4) = M(H_0) + M(H_1)$ maps $w_0^\perp \cap w_1^\perp$ into $\langle v_0 \rangle$; this implies $R \le 3$, a contradiction, and symmetrically $\langle w_0 \rangle \neq \langle w_1 \rangle$. Since $\ell \in \{2, 3\}$ is prime, all $\langle v_i \rangle$ are pairwise distinct and all $\langle w_i \rangle$ are pairwise distinct, and for every $i \neq j$ every $X \in M(H_i \cap H_j)$ satisfies $X(w_i^\perp \cap w_j^\perp) = \{0\}$ and $\im(X) \subseteq \langle v_i, v_j \rangle$.

Suppose $\ell = 3$. If $H_0, H_1, H_2$ are linearly independent, then $(H_0 \cap H_1) + (H_1 \cap H_2) + (H_2 \cap H_0) = \A^4$ shows that $\im M(\A^4) \subseteq \langle v_0, v_1, v_2 \rangle$, whence $R \le 3$, a contradiction. Suppose instead that $H_0, H_1, H_2$ are linearly dependent, so that $P := H_0 \cap H_1 = H_0 \cap H_1 \cap H_2$ satisfies $\dim M(P) = 2$. If $w_0, w_1, w_2$ (or symmetrically $v_0, v_1, v_2$) are linearly independent, then $M(P) = \{0\}$, a contradiction. Otherwise, both $W_2 := \langle w_0, w_1, w_2 \rangle$ and $V_2 := \langle v_0, v_1, v_2 \rangle$ have dimension $2$, and every $X \in M(P)$ induces a map $\overline{\F}_q^b / W_2^\perp \to V_2$ sending three distinct lines to three distinct lines. Any such map is a scalar multiple of a single linear map, which implies $\dim M(P) \le 1 < 2$, a contradiction.

Therefore $\ell = 2$. Write $H_0 = \{\lambda_0 = 0\}$ and $H_1 = \{\lambda_1 = 0\}$ with $\lambda_0 \in (\F_{q^2}^4)^\vee$ and $\lambda_1 = \varphi(\lambda_0)$, and put $P := H_0 \cap H_1$. Choose nonzero $v_0 \in \F_{q^2}^c$, $w_0 \in (\F_{q^2}^b)^\vee$ and set $v_1 := \varphi(v_0)$, $w_1 := \varphi(w_0)$. Then $V_2 := \langle v_0, v_1 \rangle$ and $W_2^\perp := w_0^\perp \cap w_1^\perp$ are $\varphi$-stable, hence defined over $\F_q$. Pick $\F_q$-rational complements $\overline{\F}_q^c = V_2 \oplus V_2'$ and $\overline{\F}_q^b = W_2^* \oplus W_2^\perp$, where $W_2^*$ has the unique $\varphi$-conjugate basis $(e_0, e_1)$ dual to $(w_0, w_1)$ ($\varphi(e_0) = e_1$). Intersecting $M(H_0)(w_0^\perp) \subseteq \langle v_0 \rangle$ and $M(H_1)(w_1^\perp) \subseteq \langle v_1 \rangle$ entry-by-entry gives
\begin{equation}\label{eq:T2-block}
  M(x) = \begin{pmatrix} c_1 \lambda_1(x) & L_0(x) & \lambda_1(x) \mathbf{a}^T \\ L_1(x) & c_0 \lambda_0(x) & \lambda_0(x) \varphi(\mathbf{a})^T \\ \lambda_1(x) \mathbf{d} & \lambda_0(x) \varphi(\mathbf{d}) & 0_{(c-2) \times (b-2)} \end{pmatrix},
\end{equation}
where $c_1 \in \F_{q^2}$, $c_0 = \varphi(c_1)$, $L_0 \in (\F_{q^2}^4)^\vee$, $L_1 = \varphi(L_0)$, $\mathbf{a}^T \in (W_2^\perp)^\vee \otimes_{\F_q} \F_{q^2}$, and $\mathbf{d} \in V_2' \otimes_{\F_q} \F_{q^2}$. Because $R = 4$, the functionals $\mathbf{a}^T, \varphi(\mathbf{a})^T$ are linearly independent and the vectors $\mathbf{d}, \varphi(\mathbf{d})$ are linearly independent. Choose $\F_q$-rational complements $V_2' = \langle \mathbf{d}, \varphi(\mathbf{d}) \rangle \oplus V_2''$ and $W_2^\perp = U'' \oplus (\ker \mathbf{a}^T \cap \ker \varphi(\mathbf{a})^T)$ with the unique $\varphi$-conjugate dual basis $(h_3, h_4)$ of $U''$ satisfying $\mathbf{a}^T(h_3) = 1$, $\mathbf{a}^T(h_4) = 0$, and $\varphi(h_3) = h_4$. Since $\dim M(P) = 2$, the functionals $(\lambda_0, \lambda_1, L_0, L_1)$ define a $\varphi$-equivariant coordinate change on $\A^4$, descending to $\GL_4(\F_q)$, that replaces $L_0, L_1$ by $\gamma_0, \gamma_1$. The column replacement $(e_0', e_1') := (e_0 - c_1 h_3,\, e_1 - c_0 h_4)$ satisfies $\varphi(e_0') = e_1'$, so it descends to $\GL_b(\F_q)$ and annihilates $c_1 \lambda_1$ and $c_0 \lambda_0$. The resulting top-left $4 \times 4$ block is
\[
  \begin{pmatrix} 0 & \gamma_0 & \lambda_1 & 0 \\ \gamma_1 & 0 & 0 & \lambda_0 \\ \lambda_1 & 0 & 0 & 0 \\ 0 & \lambda_0 & 0 & 0 \end{pmatrix}
\]
with rows $5,\dots,c$ and columns $5,\dots,b$ identically zero. Finally, swapping $\lambda_0 \leftrightarrow \lambda_1$ (Frobenius conjugation $\lambda \mapsto \bar{\lambda} \in \GL_2(\F_q)$ on $\F_{q^2}$) and permuting the two $\F_q$-defined $2$-dimensional blocks produces $T_2$ padded with $b - 4$ zero columns and $c - 4$ zero rows via a transformation in $\GL_4(\F_q) \times \GL_b(\F_q) \times \GL_c(\F_q)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gr3-complete}]
We prove parts~(1), (2), and~(3) together, organizing the geometric analysis over $\overline{F}$ first and then specializing to finite fields.

\emph{Step~1: Proof of part~(1) ($\SR_F(T) \le 4$ for $\GR(T) \le 3$ over every perfect field $F$).} If $T = 0$, $\GR(T) = \SR_F(T) = 0$. Assume $1 \le \GR(T) \le 3$. Observe two general reductions valid over every perfect field $F$:
\begin{itemize}[leftmargin=2em]
  \item \emph{Reduction~1 (Dominant top component):} If $Z_T$ (or $Z_{xz}, Z_{yz}$) has a top component projecting dominantly onto a coordinate factor, then the corresponding flattening space has commutative rank $\GR(T)$. By mode-invariance of $\SR_F(T)$ and Theorem~\ref{thm:ncrk-popcount}(3), $\SR_F(T) \le g(\GR(T))$, which equals $1$ at $\GR = 1$, $3$ at $\GR = 2$, and $4$ at $\GR = 3$.
  \item \emph{Reduction~2 (Linear-product component):} If $Z_T$ (or $Z_{xz}, Z_{yz}$) has a linear-product component $U \times W$ over $\overline{F}$, then applying the subspace-lattice argument of Lemma~\ref{lem:ncrk-descent} to $U_W := \{x \in \overline{F}^a : B(x, W) = 0\}$ and $f(W) := \dim W + \dim U_W$ produces an $F$-defined linear-product component $U^* \times W^*$ with $\codim U^* + \codim W^* = \GR(T)$; hence $\SR_F(T) = \GR(T)$.
\end{itemize}
For $\GR(T) \le 2$, the geometric ($\overline{F}$) dichotomy in the proof of~\cite[Proposition~6.1(2)]{Tom26a} shows that every top component of $Z_T$ over $\overline{F}$ is either dominant or a linear-product component; Reductions~1 and~2 therefore establish $\SR_F(T) = 1$ at $\GR = 1$ and $\SR_F(T) \le 3$ at $\GR = 2$.

Assume now that $\GR(T) = 3$ and neither Reduction~1 nor Reduction~2 applies (in particular $a, b, c \ge 4$). Fix any top-dimensional irreducible component $C \subseteq Z_T$ over $\overline{F}$, with projections $Y_X, Y_Y$. By Lemma~\ref{lem:codim-sum}, $d_X = d_Y = 1$ and $r_X = r_Y = 2$, with $C = K(Y_X) = K_Y(Y_Y)$. Let $C^\circ := C \cap \pi_X^{-1}(Y_X^\circ) \cap \pi_Y^{-1}(Y_Y^\circ)$, and for $(x, y) \in C^\circ$ put $U_y := \ker N(y) \subseteq Y_X$ and $L_x := \ker M(x) \subseteq Y_Y$, each of codimension $2$.

\emph{Case~I: Both $Y_X$ and $Y_Y$ are nonlinear hypersurfaces over $\overline{F}$.} We split into two subcases:
\begin{itemize}[leftmargin=2em]
  \item \emph{Subcase~IA ($\exists (x_0, y_0) \in C^\circ$ with $B(U_{y_0}, L_{x_0}) \neq 0$).} Put $U_0 := U_{y_0}$ and $L_0 := L_{x_0}$. Every matrix in $\cL := M(U_0)$ has rank at most $2$, while $\rank M(x_0) = 2$ with kernel $L_0$. Because $B(U_0, L_0) \neq 0$, $\cL$ is not of Type $(0, 2)$. Apply Lemma~\ref{lem:rank2-class} to $\cL$:
  \begin{enumerate}[label=(\roman*)]
    \item If $\cL$ is of Type $(1, 1)$ with $M(U_0)(w_0^\perp) \subseteq \langle v_0 \rangle$, then for every $x \in U_0 \cap Y_X^\circ$, the condition $\rank M(x) = 2$ implies $\ker M(x) \subseteq w_0^\perp$. Define the irreducible vector bundle $Z_0 := \overline{\{(x,y) : x \in U_0 \cap Y_X^\circ,\, y \in \ker M(x)\}}$, whose projection closure $\overline{\pi_Y(Z_0)}$ is an irreducible subset of $w_0^\perp \cap Y_Y$. Since $B(U_0, L_0) \neq 0$, $\ker M(x)$ is non-constant on $U_0 \cap Y_X^\circ$, so $\overline{\pi_Y(Z_0)}$ contains two distinct $(b-2)$-planes inside $w_0^\perp$; hence $Y_Y = w_0^\perp$, contradicting the nonlinearity of $Y_Y$.
    \item If $\cL$ is of Type~4 ($\Alt_3$), then $B(U_0, L_0) \neq 0$ implies $\dim \cL \in \{2, 3\}$. Since the kernels of $\Alt_3$ sweep out $\A^b$ when $\dim \cL = 3$ and a linear hyperplane when $\dim \cL = 2$, this contradicts the nonlinearity of $Y_Y$ (which has codimension $1$).
    \item Hence $\cL$ is of Type $(2, 0)$, with $\im M(U_0) \subseteq V_0$ ($\dim V_0 = 2$). The irreducible variety $Z_0 \subseteq C \cap (U_0 \times Y_Y)$ has dimension $a + b - 4$, so $\dim \pi_Y(Z_0) \ge b - 2$. If $\dim \pi_Y(Z_0) = b - 2$, then the generic fiber has dimension $a - 2$, which implies $U_0 \times \overline{\pi_Y(Z_0)} \subseteq Z_T$, hence $\overline{\pi_Y(Z_0)} = L_0$ and $B(U_0, L_0) = 0$, a contradiction. Thus $\overline{\pi_Y(Z_0)} = Y_Y$, and generic $y \in Y_Y$ has fiber dimension at least $a - 3$; this ensures $\rank(N(y)|_{U_0}) \le 1$ on $Y_Y$. Suppose $\rank(N(y)|_{U_0}) \le 1$ on all of $\A^b_{\overline{F}}$, and put $\cN := \{N(y)|_{U_0} : y \in \overline{F}^b\} \subseteq \Hom(U_0, V_0)$. If $\dim \cN \le 1$, then all maps in $\cN$ share a $1$-dimensional image, contradicting $\rank M(x_0) = 2$. If $\dim \cN \ge 2$, then~\cite[Lemma~11.1]{Gan26} produces either a common $1$-dimensional image (again contradicting $\rank M(x_0) = 2$) or a hyperplane $U_0' \subseteq U_0$ of dimension $a - 3$ with $U_0' \subseteq \ker M$, in which case $\ker M \times \A^b_{\overline{F}} \subseteq Z_T$ is a linear-product component, contradicting our assumption that Reduction~2 does not apply. Therefore some $2 \times 2$ minor of $N(y)|_{U_0}$ is a nonzero quadratic form vanishing on the irreducible nonlinear hypersurface $Y_Y = \{H(y) = 0\}$. We conclude that $\deg H = 2$ and $H(y) = \gamma(L_1(y) L_4(y) - L_2(y) L_3(y))$ for some $\gamma \in \overline{F}^\times$ and $\overline{F}$-linear forms $L_1, \dots, L_4$, with $H$ dividing every $3 \times 3$ minor of $N(y)$.
  \end{enumerate}
  Let $V := \{v \in \overline{F}^b : H(y + t v) = H(y)\ \forall y, t\}$ be the translation radical of $H$. Then $V$ is a linear subspace of $\overline{F}^b$, $V \subseteq Y_Y$ (as $H(v) = H(0) = 0$), and $\bigcap_{i=1}^4 \ker L_i \subseteq V$ implies $\codim_{\overline{F}^b}(V) \le 4$. Set $m_V := \max_{v \in V} \rank N(v) \in \{0, 1, 2\}$:
  \begin{itemize}[leftmargin=1.5em]
    \item If $m_V = 0$, then $V \subseteq \ker N$, so the $F$-defined subspace $\ker N$ has codimension at most $4$; an $F$-complement covers $T$ with at most $4$ $Y$-slices, so $\SR_F(T) \le 4$.
    \item If $m_V = 2$, pick $v \in V$ with $\rank N(v) = 2$ and put $N(v) = \bigl(\begin{smallmatrix} I_2 & 0 \\ 0 & 0 \end{smallmatrix}\bigr)$ over $\overline{F}$. Because $H(t v + w) = H(w)$, every $3 \times 3$ minor of $t N(v) + N(w)$ vanishes on $\{H(w) = 0\}$ and is divisible by $H(w)$ in $\overline{F}[t, w]$; its $t^2$-coefficient $s_{i,j}(w)$, which has degree $1$, therefore vanishes identically, so $N(\overline{F}^b)$ admits a $(2, 2)$-compression. By Lemma~\ref{lem:ncrk-descent}, $\SR_F(T) \le \ncrk(N) \le 4$.
    \item If $m_V = 1$, pick $v \in V$ with $\rank N(v) = 1$, put $N(v) = E_{1,1}$ over $\overline{F}$, and let $\widetilde{N}(w)$ be the bottom-right $(c-1) \times (a-1)$ block of $N(w)$. Every $2 \times 2$ minor of $\widetilde{N}(w)$ is the $t^1$-coefficient of a $3 \times 3$ minor of $t N(v) + N(w)$, hence an $\overline{F}$-scalar multiple of $H(w)$. Localizing at the height-$1$ prime $(H)$ in $\overline{F}[w]$ (a discrete valuation ring), $\widetilde{N}(w) \bmod H$ has rank at most $1$, so by Smith normal form every $3 \times 3$ minor of $\widetilde{N}(w)$ is divisible by $H^2$, which has degree $4 > 3$, and thus vanishes identically; hence $\crk(\widetilde{N}) \le 2$. Moreover, $\widetilde{N}(\overline{F}^b)$ cannot be $3$-dimensional $\Alt_3$, because the $2 \times 2$ minors $\pm u^2, \pm s^2, \pm t^2, \pm us, \pm ut, \pm st$ of $\Alt_3$ span a $6$-dimensional space of quadratic forms, whereas all $2 \times 2$ minors of $\widetilde{N}$ lie in $\overline{F} \cdot H$. By Lemma~\ref{lem:rank2-class} and the bound $\ncrk(\cS) \le 2$ for at most $2$-dimensional subspaces of $\Alt_3$ proved in Theorem~\ref{thm:ncrk-popcount}(2), we obtain $\ncrk(\widetilde{N}) \le 2$. Adjoining row $1$ and column $1$ of $N(w)$ gives $\ncrk(N) \le 4$, hence $\SR_F(T) \le 4$ by Lemma~\ref{lem:ncrk-descent}.
  \end{itemize}

  \item \emph{Subcase~IB ($B(U_y, L_x) = 0$ for all $(x, y) \in C^\circ$).} Consider the regular morphism $\phi : C^\circ \to \Gr(a-2, a) \times \Gr(b-2, b)$, $(x, y) \mapsto (\ker N(y), \ker M(x))$. For any $(U_0, L_0) = \phi(x_0, y_0)$, we have $\phi^{-1}(U_0, L_0) \subseteq U_0 \times L_0$, while conversely every $(x, y) \in (U_0 \cap Y_X^\circ) \times (L_0 \cap Y_Y^\circ)$ satisfies $\ker M(x) = L_0$ and $\ker N(y) = U_0$. Hence every fiber of $\phi$ has dimension $a + b - 4$, and $\Gamma := \overline{\phi(C^\circ)}$ is an irreducible projective curve over $\overline{F}$ with non-constant projections $\Gamma_X \subseteq \Gr(a-2, a)$ and $\Gamma_Y \subseteq \Gr(b-2, b)$ satisfying $U_t \times L_t \subseteq Z_T$ for all $t \in \Gamma$, $\overline{\bigcup_t U_t} = Y_X$, and $\overline{\bigcup_t L_t} = Y_Y$.
  \begin{itemize}[leftmargin=1.5em]
    \item Suppose $U_{t_1} + U_{t_2} \neq \A^a_{\overline{F}}$ for all $t_1, t_2 \in \Gamma$, so that the projective lines $\ell_t := \PP(U_t^\perp) \subset \PP((\overline{F}^a)^\vee)$ pairwise intersect. Fixing distinct $\ell_{t_1}, \ell_{t_2}$ meeting at $[h]$ and spanning a plane $\PP(V_3)$, every $\ell_t$ either contains $[h]$ or lies in $\PP(V_3)$; by irreducibility of $\Gamma$, one holds for all $t \in \Gamma$. The first implies $Y_X = h^\perp$, contradicting the nonlinearity of $Y_X$. The second gives $V_3^\perp \subseteq U_t$ for all $t$, hence $B(V_3^\perp, \mathrm{span}(\bigcup_t L_t)) = 0$. If $\mathrm{span}(\bigcup_t L_t) = \A^b_{\overline{F}}$, then $V_3^\perp \subseteq \ker M$ produces the linear-product component $\ker M \times \A^b_{\overline{F}} \subseteq Z_T$, a contradiction; otherwise $Y_Y$ is linear, again a contradiction. Symmetrically, $L_{t_1} + L_{t_2} \neq \A^b_{\overline{F}}$ for all $t_1, t_2 \in \Gamma$ is impossible.
    \item Thus generic pairs $(t_1, t_2) \in \Gamma \times \Gamma$ satisfy $U_{t_1} + U_{t_2} = \A^a_{\overline{F}}$ and $L_{t_1} + L_{t_2} = \A^b_{\overline{F}}$. Then $B(\A^a_{\overline{F}}, L_{t_1} \cap L_{t_2}) = 0$, so $L_{t_1} \cap L_{t_2} \subseteq K_N := \ker N$ and $\codim(K_N) \le 4$. Since $\codim(K_N) \le 3$ would produce a linear-product component $\A^a_{\overline{F}} \times K_N \subseteq Z_T$, we obtain $\codim(K_N) = 4$ and $L_{t_1} \cap L_{t_2} = K_N$ generically; symmetrically $\codim(K_M) = 4$ where $K_M := \ker M$. Since $K_M$ is $F$-defined of codimension $4$, an $F$-complement of $K_M$ covers $T$ with $4$ $X$-slices, so $\SR_F(T) \le 4$.
  \end{itemize}
\end{itemize}

\emph{Case~II: At least one of $Y_X, Y_Y$ is a linear hyperplane over $\overline{F}$.} By $X \leftrightarrow Y$ symmetry (preserving $\SR_F(T)$), assume $Y_X = H_0 \subset \overline{F}^a$ is a hyperplane with $r(H_0) = 2$. Because $Z_T$ has finitely many irreducible components, the $\Gal(\overline{F}/F)$-orbit $\{H_0, H_1, \dots, H_{\ell-1}\}$ of $H_0$ is finite ($\ell \ge 1$).
\begin{itemize}[leftmargin=2em]
  \item If $\ell = 1$, then $H_0 = \{\lambda(x) = 0\}$ is $F$-defined for some nonzero $\lambda \in (F^a)^\vee$. Choose $e_0 \in F^a$ with $\lambda(e_0) = 1$, so $F^a = F e_0 \oplus H_0(F)$. Since $\crk(M|_{H_0}) = 2$, Theorem~\ref{thm:ncrk-popcount}(3) implies $\SR_F(T|_{H_0}) \le 3$, and the decomposition $T(x, y, z) = \lambda(x)\,T(e_0, y, z) + T|_{H_0}(x - \lambda(x)e_0, y, z)$ gives $\SR_F(T) \le 1 + 3 = 4$.
  \item If $\ell \ge 2$, apply Lemma~\ref{lem:rank2-class} to $\cL_0 := M(H_0)$. Types $(2, 0)$ and $(0, 2)$ produce linear-product components, contradicting our assumption that Reduction~2 does not apply. If $\cL_0$ is of Type~4 ($\Alt_3$), then $\dim M(H_0) \le 3$, so $\codim(\ker M) = \dim M(\overline{F}^a) \le 4$, and an $F$-complement of $\ker M$ implies $\SR_F(T) \le 4$. Otherwise $\cL_0$ is of Type $(1, 1)$. By the uniqueness of Type-$(1, 1)$ pairs proved in Proposition~\ref{prop:4bc-unique}, $\Stab_{\Gal(\overline{F}/F)}(H_0)$ fixes the unique pair $(\langle v_0 \rangle, \langle w_0 \rangle)$ of $M(H_0)$, so Galois conjugation assigns each $H_i$ ($0 \le i < \ell$) its well-defined unique pair $(\langle v_i \rangle, \langle w_i \rangle)$.
  \begin{enumerate}[label=(\roman*)]
    \item All $\langle v_i \rangle$ are pairwise distinct and all $\langle w_i \rangle$ are pairwise distinct. Indeed, if $\langle v_i \rangle = \langle v_j \rangle$ for some $i < j$, then for every $y \in w_i^\perp \cap w_j^\perp$ (a subspace of codimension at most $2$), every coordinate of $M(x) y$ modulo $\langle v_i \rangle$ vanishes on both distinct hyperplanes $H_i$ and $H_j$, hence identically; this implies $\rank M(x) \le 3$ everywhere, contradicting our assumption that Reduction~1 does not apply. Symmetrically (via $M(x)^T$), $\langle w_i \rangle \neq \langle w_j \rangle$.
    \item We must have $\ell = 2$. Suppose $\ell \ge 3$. If $\dim \langle v_0, v_1, v_2 \rangle = 3$, then for every $y$ in the subspace $w_0^\perp \cap w_1^\perp \cap w_2^\perp$, which has codimension at most $3$, each coordinate of $M(x) y$ in a basis extending $(v_0, v_1, v_2)$ vanishes on at least two of the distinct hyperplanes $H_0, H_1, H_2$, hence identically; consequently $\rank M(x) \le 3$ on all of $\A^a$, so Reduction~1 applies to $T$, a contradiction. Symmetrically $\dim \langle w_0, w_1, w_2 \rangle \neq 3$. Otherwise $V_2 := \langle v_0, v_1, v_2 \rangle$ and $W_2 := \langle w_0, w_1, w_2 \rangle$ both have dimension $2$. For $y \in W_2^\perp = w_0^\perp \cap w_1^\perp$, every coordinate of $M(x) y$ outside $V_2$ vanishes on $H_0$ and $H_1$, hence identically, so $M(x)(W_2^\perp) \subseteq V_2$. Writing $H_i = \{\lambda_i = 0\}$ and choosing a basis of $V_2$ with $v_0 = (1, 0)^T$, $v_1 = (0, 1)^T$, $v_2 = (1, 1)^T$, the conditions on $H_0$ and $H_1$ imply $M(x) y = (\lambda_1(x)\alpha_1(y),\; \lambda_0(x)\alpha_0(y))^T$ on $W_2^\perp$ for functionals $\alpha_0, \alpha_1 \in (W_2^\perp)^\vee$. On $H_2$, the condition $M(x) y \in \langle v_2 \rangle$ requires $\lambda_1(x)\alpha_1(y) = \lambda_0(x)\alpha_0(y)$ for all $x \in H_2$ and $y \in W_2^\perp$. If $\lambda_0, \lambda_1, \lambda_2$ are linearly independent, then $\alpha_0 = \alpha_1 = 0$ and $\rank M(x) \le 2$ everywhere, contradicting $\GR(T) = 3$. If $\lambda_2 = c_1 \lambda_1 - c_0 \lambda_0$ with $c_0, c_1 \neq 0$, then $c_0 \alpha_1 = c_1 \alpha_0$, so the subspace $W_2^\perp \cap \ker \alpha_1$, which has codimension at most $3$, lies in $\ker M(x)$ for all $x$; we again obtain $\rank M(x) \le 3$ everywhere, contradicting our assumption that Reduction~1 does not apply.
  \end{enumerate}
  Thus $\ell = 2$. Writing $H_0 = \{\lambda_0 = 0\}$ and $H_1 = \{\lambda_1 = 0\}$ and choosing complements $\overline{F}^c = \langle v_0, v_1 \rangle \oplus V_2'$ and $\overline{F}^b = W_2^* \oplus (w_0^\perp \cap w_1^\perp)$ over $\overline{F}$, we intersect $M(H_0)(w_0^\perp) \subseteq \langle v_0 \rangle$ and $M(H_1)(w_1^\perp) \subseteq \langle v_1 \rangle$ entry-by-entry to obtain
  \[
    M(x) = \begin{pmatrix} c_1 \lambda_1(x) & L_0(x) & \lambda_1(x) \mathbf{a}_1^T \\ L_1(x) & c_0 \lambda_0(x) & \lambda_0(x) \mathbf{a}_0^T \\ \lambda_1(x) \mathbf{d}_1 & \lambda_0(x) \mathbf{d}_0 & 0_{(c-2) \times (b-2)} \end{pmatrix}
  \]
  over $\overline{F}$. Every entry of $M(x)$ is a linear combination of $\lambda_0, \lambda_1, L_0, L_1$, so $\codim(\ker M) = \dim M(\overline{F}^a) \le 4$, and an $F$-complement of $\ker M$ shows that $\SR_F(T) \le 4$.
\end{itemize}

We now verify sharpness in every characteristic. For $A_3$ ($\GR = 2$), any $2$-slice cover over $\overline{F}$ would produce either a compression of size $2$ (contradicting $\ncrk(\Alt_3) = 3$) or a hyperplane in $\Alt_3$ of rank at most $1$, which is impossible; thus $\SR_F(A_3) = 3$. For the $4 \times 4 \times 4$ matrix multiplication tensor $M_{\langle 2 \rangle}(X, Y, Z) = \tr(XYZ)$, the determinant quadric implies $\GR(M_{\langle 2 \rangle}) \le 3$. Suppose $\SR_{\overline{F}}(M_{\langle 2 \rangle}) \le 3$ via $(s_X, s_Y, s_Z)$ slices with $s_X + s_Y + s_Z = 3$. By cyclic symmetry we may assume $s_Z = \min(s_X, s_Y, s_Z) \in \{0, 1\}$. We then obtain subspaces $U, V, W \subseteq \Mat_2(\overline{F})$ of codimensions $s_X, s_Y, s_Z$ with $UV \subseteq W^\perp$ and $\dim W^\perp = s_Z$. When $s_Z = 0$, we have $\dim U + \dim V = 5$, so one of $U$ or $V$ has dimension at least $3$ and hence contains an invertible matrix, contradicting $UV = 0$. When $s_Z = 1$, we must have $s_X = s_Y = s_Z = 1$, so $\dim U = \dim V = 3$; choosing an invertible matrix $A \in U$ gives $\dim(UV) \ge \dim(AV) = 3 > 1$, a contradiction. Thus $\SR_F(M_{\langle 2 \rangle}) = 4$ and $\GR(M_{\langle 2 \rangle}) = 3$.

For the full $6 \times 4 \times 4$ alternating space $\Alt_4$ (with zero diagonal in characteristic $2$), the identity $y^T M(x) y \equiv 0$ implies $\GR(\Alt_4) \le 3$. If $\SR_{\overline{F}}(\Alt_4) \le 3$ via $(s_X, s_Y, s_Z)$ slices, restricting to a $(6 - s_X)$-dimensional subspace $L' \subseteq \Alt_4$ produces an $(s_Z, s_Y)$-compression of size $3 - s_X$. This is impossible in every case. For $s_X = 3$, we have $\dim L' = 3 > 0$. For $s_X = 2$, every nonzero alternating matrix has even rank at least $2$. For $s_X = 1$, any $(2, 0)$-, $(0, 2)$-, or $(1, 1)$-compressed subspace of $\Alt_4$ has dimension at most $3 < 5$, since a $3 \times 3$ alternating block of rank at most $1$ vanishes. Finally, for $s_X = 0$, the space $\Alt_4$ contains a matrix of rank $4$. Thus $\SR_F(\Alt_4) = 4$ and $\GR(\Alt_4) = 3$. Over $\F_q$, the tensor $T_2$ also attains $\SR_{\F_q}(T_2) = 4$ while $\SR_{\overline{\F}_q}(T_2) = 3$, since $\limsup_{m\text{ odd}}\AR_{\F_{q^m}}(T_2) = 4$. This proves part~(1).

\emph{Step~2: Proof of part~(2)(a) (convergent case over $\F_q$).} Suppose $F = \F_q$ and $Z_T$ has an $\F_q$-rational top-dimensional irreducible component $C$. Then $\AR_{\F_{q^m}}(T) \to \GR(T)$ by~\cite[Theorem~5.3]{Gan26}. If $\GR(T) \le 2$, then $\AR_{\F_q}(T) \le \GR(T)$ by~\cite[Proposition~6.1(2)]{Tom26a}. Assume $\GR(T) = 3$ and suppose for contradiction that $\#Z_T(\F_q) < q^{a + b - 3}$. By~\eqref{eq:proj-lb} and Lemma~\ref{lem:codim-sum}, $d_X = d_Y = 1$, $r_X = r_Y = 2$, and both $Y_X$ and $Y_Y$ are geometrically irreducible nonlinear hypersurfaces defined over $\F_q$, placing $T$ in Case~I of Step~1.
\begin{itemize}[leftmargin=2em]
  \item In Subcase~IA, $Y_Y = \{H(y) = 0\}$ is an $\F_q$-defined geometrically irreducible quadric cone of rank $3$ or $4$. In characteristic $2$, perfection of $\F_q$ collapses any quadratic form whose polar bilinear form has rank $2$ to a rank-$3$ conic cone $y_1 y_2 + y_3^2$ via $c_3 y_3^2 + c_4 y_4^2 = (\sqrt{c_3}y_3 + \sqrt{c_4}y_4)^2$. If $\rank(H) = 3$ (a cone over a smooth conic in $\PP^2$), then $\#Y_Y(\F_q) = q^{b-1}$; if $\rank(H) = 4$ and $H$ is hyperbolic (a $Q_4^+$ cone), then $\#Y_Y(\F_q) = q^{b-1} + q^{b-2} - q^{b-3} > q^{b-1}$. Both cases imply $\#Z_T(\F_q) \ge q^{a+b-3}$ via~\eqref{eq:proj-lb}, a contradiction. If $\rank(H) = 4$ and $H$ is elliptic (a $Q_4^-$ cone), then Lemma~\ref{lem:q4m-vertex} directly gives $\#Z_T(\F_q) \ge q^{a+b-3}$, again a contradiction.
  \item In Subcase~IB, we proved $\codim(K_M) = \codim(K_N) = 4$ and $K_N \subseteq L_t$ for all $t \in \Gamma$ (as $K_N \subseteq \ker M(x) = L_x$ on $C^\circ$). Modding out the $\F_q$-defined subspaces $K_M$ and $K_N$ produces an $\F_q$-defined $4 \times 4 \times c$ tensor $T'$ with $Z_T \cong Z_{T'} \times K_M \times K_N$ over $\F_q$, $\GR(T') = 3$, $\#Z_T(\F_q) = q^{a+b-8}\#Z_{T'}(\F_q)$, and nonlinear geometrically irreducible hypersurface $Y'_Y = Y_Y/K_N = \{H(y_1,y_2,y_3,y_4) = 0\} \subset \A^4$ swept out by the irreducible $1$-dimensional family of $2$-planes $\overline{L}_t = L_t/K_N$ whose generic pairs satisfy $\overline{L}_{t_1} \cap \overline{L}_{t_2} = \{0\}$. Since $\GR(T') = 3$, some $3 \times 3$ minor of the $c \times 4$ matrix $N'(y)$ is a nonzero cubic vanishing on $Y'_Y$, so $\deg H \in \{2, 3\}$. If $\deg H = 2$, then $Y'_Y \subset \A^4$ is an irreducible quadric, so the argument of Subcase~IA in Step~2 gives $\#Z_{T'}(\F_q) \ge q^5$, a contradiction. If $\deg H = 3$, Lemma~\ref{lem:ruled-cubic} gives $\#Y'_Y(\F_q) \ge q^3$, so~\eqref{eq:proj-lb} yields $\#Z_{T'}(\F_q) \ge q^3 \cdot q^{4-2} = q^5$ and $\#Z_T(\F_q) \ge q^{a+b-3}$, a contradiction.
\end{itemize}
This proves part~(2)(a).

\emph{Step~3: Proof of part~(2)(b) (non-convergent case over $\F_q$) and part~(3).} Suppose $F = \F_q$ and $Z_T$ has no $\F_q$-rational top-dimensional irreducible component. Then $\GR(T) = 3$~\cite[Theorem~11.2]{Gan26}, and neither Reduction~1 (since $K(\A^a)$ or $K_Y(\A^b)$ would be $\F_q$-rational) nor Reduction~2 (by~\cite[Theorem~12.1]{Gan26}) applies. In Case~I of Step~1:
\begin{itemize}[leftmargin=2em]
  \item The argument of Subcase~IA in Step~1 yields an irreducible quadratic form $H$ dividing every $3 \times 3$ minor of $N(y)$. If $\varphi(Y_Y) = Y_Y$, then $C = K_Y(Y_Y)$ is $\F_q$-rational, a contradiction. If $\varphi(Y_Y) \neq Y_Y$, then the degree-$4$ polynomial $H \cdot \varphi(H)$ divides every $3 \times 3$ minor of $N(y)$, each of which has degree at most $3$, so $\rank N(y) \le 2$ everywhere and $\GR(T) \le 2$, a contradiction.
  \item By the argument of Subcase~IB in Step~1, modding out $K_M$ and $K_N$ reduces $T$ to a non-convergent $4 \times 4 \times c$ tensor $T'$, which by Proposition~\ref{prop:4bc-unique} is equivalent to padded $T_2$; since $T_2$ has linear hyperplane projections, this contradicts the nonlinearity of $Y_X$ and $Y_Y$.
\end{itemize}
Thus Case~II of Step~1 holds with $\ell \ge 2$. Notice that the $X \leftrightarrow Y$ swap $T_2^{\mathrm{swap}}$ of $T_2(X, Y, Z) = \Tr_{\F_{q^2}/\F_q}(\lambda v z + (\lambda u + \gamma \bar{v}) w)$ is $\GL_4(\F_q)^3$-equivalent to $T_2$, since
\[
  T_2\bigl((u, v),\, (\lambda, \gamma),\, (z, w)\bigr) = T_2\bigl((\gamma, \bar{\lambda}),\, (\bar{v}, u),\, (z, \bar{w})\bigr),
\]
which specifies the $\F_q$-linear isomorphisms $X = (\lambda, \gamma) \mapsto (\gamma, \bar{\lambda})$, $Y = (u, v) \mapsto (\bar{v}, u)$, and $Z = (z, w) \mapsto (z, \bar{w})$. Thus swapping $X$ and $Y$ if needed preserves $\GL_a(\F_q) \times \GL_b(\F_q) \times \GL_c(\F_q)$-equivalence to padded $T_2$, so we may assume $Y_X = H_0$ is a hyperplane with Frobenius orbit length $\ell \ge 2$. In Case~II of Step~1:
\begin{itemize}[leftmargin=2em]
  \item If $\cL_0 = M(H_0)$ is of Type~4 ($\Alt_3$), then $\codim(\ker M) \le 4$; modding out $\ker M$ yields a non-convergent $a' \times b \times c$ tensor $T'$ with $a' \le 4$, so $a' = 4$ by~\cite[Theorem~11.3]{Gan26}, $\ker M \subseteq H_0$, and $H_0/\ker M$ is a minimizing hyperplane of $T'$ of Type~4, which is ruled out by the Type~4 analysis in the proof of Proposition~\ref{prop:4bc-unique}.
  \item Otherwise $\cL_0$ is of Type $(1, 1)$. Step~1 shows that $\ell = 2$ and $\codim(\ker M) \le 4$; since $\codim(\ker M) \le 3$ contradicts~\cite[Theorem~11.3]{Gan26}, we have $\codim(\ker M) = 4$ and $a \ge 4$. Choosing an $\F_q$-complement $\F_q^a = U_4 \oplus \ker M$, the restriction $T|_{U_4}$ is a non-convergent $4 \times b \times c$ tensor over $\F_q$. By Proposition~\ref{prop:4bc-unique}, $T|_{U_4}$ is $\GL_4(\F_q) \times \GL_b(\F_q) \times \GL_c(\F_q)$-equivalent to $T_2$ padded with $b - 4$ zero columns and $c - 4$ zero rows. Restoring $\ker M$ pads $T_2$ with $a - 4$ zero $X$-slices, and multiplying the $4 \times 4 \times 4$ point count of~\cite[Theorem~B]{Gan26} by $q^{m(a-4)} q^{m(b-4)} = q^{m(a+b-8)}$ gives the stated formula.
\end{itemize}

For part~(3): if $T \neq 0$ lies in case~(2)(a), then $1 \le \GR(T) \le 3$ and $\AR_{\F_q}(T) \le \GR(T) < \frac{4}{3}\GR(T)$. If $T$ lies in case~(2)(b), then $\GR(T) = 3$ and $\AR_{\F_q}(T) = 4 - \log_q(3 - 2 q^{-2}) < 4 = \frac{4}{3}\GR(T)$ for every prime power $q \ge 2$, because $3 - 2 q^{-2} \ge 5/2 > 1$. At $q = 2$, $4 - \log_2(5/2) \approx 2.6781 < 3$, so $\AR_{\F_2}(T) \le \GR(T)$ holds for every $T$ with $\GR(T) \le 3$. The characterization by concise core is immediate from part~(2).
\end{proof}

\section{Higher Formats and Block-Diagonal Determinantal Tensors}\label{sec:higher-q173}

\begin{proof}[Proof of Proposition~\ref{prop:higher-q173}]
(1) For $T \in \F_q^{4 \times b \times c}$, we have $\GR(T) \le 4$. If $\GR(T) \le 3$, apply Theorem~\ref{thm:gr3-complete}(2)(a); if $\GR(T) = 4$, then $\{0\} \times \A^b \subseteq Z_T$ gives $\#Z_T(\F_q) \ge q^b = q^{4 + b - 4}$.

For $T \in \F_q^{5 \times 5 \times 5}$, we have $\GR(T) \le 5$. The case $\GR(T) \le 3$ follows from Theorem~\ref{thm:gr3-complete}, and the case $\GR(T) = 5$ follows immediately from $\{0\} \times \A^5 \subseteq Z_T$. Assume $\GR(T) = 4$, so we must show that $\#Z_T(\F_q) \ge q^6$, and let $C \subseteq Z_T$ be an $\F_q$-rational top component. If $d_X = 0$ or $d_Y = 0$, then~\eqref{eq:proj-lb} gives $\#Z_T(\F_q) \ge q^6$. Otherwise $d_X, d_Y \ge 1$, and by Lemma~\ref{lem:codim-sum} either $C$ is a linear-product component, in which case the bound holds, or $d_X + d_Y \le 3$, so at least one of $d_X, d_Y$ equals $1$. By symmetry assume $d_Y = 1$ and $r_Y = 3$, with geometrically irreducible $\F_q$-defined hypersurface $Y_Y = \{H(y_1,\dots,y_5) = 0\} \subset \A^5$ on which $\rank N(y) \le 3$.
\begin{itemize}[leftmargin=2em]
  \item If $\det N(y) \equiv 0$, then $\rank N(y) \le 4$ for every $y \in \A^5$, so $\#Z_T(\F_q) = \sum_{y \in \F_q^5} q^{5 - \rank N(y)} \ge q^5 \cdot q = q^6$.
  \item If $\det N(y) \not\equiv 0$, localizing at the height-$1$ prime $(H)$ in $\overline{\F}_q[y_1,\dots,y_5]$ puts $N(y)$ into Smith normal form with at least two diagonal entries divisible by $H$ (since $\rank(N \bmod H) \le 3$), so $H^2 \mid \det N(y)$. As $\deg(\det N) = 5$, we obtain $\deg H \le 2$. If $\deg H = 1$, then $\#Y_Y(\F_q) = q^4$ and~\eqref{eq:proj-lb} yields $\#Z_T(\F_q) \ge q^6$. If $\deg H = 2$, the classification of geometrically irreducible quadratic forms in $5$ variables over $\F_q$ leaves four cases. In characteristic $2$, perfection of $\F_q$ makes $y_5 \mapsto y_5^2$ a bijection on $\F_q$, so $Q_5(y) = y_1 y_2 + y_3 y_4 + y_5^2$ satisfies $\#Q_5(\F_q) = q^4$, and any quadric with $\rank B_H = 2$ collapses to a rank-$3$ conic cone. Specifically, $Y_Y$ is a smooth parabolic quadric $Q_5$ with $\#Y_Y(\F_q) = q^4$, a rank-$3$ quadric cone with $\#Y_Y(\F_q) = q^4$, a hyperbolic $Q_4^+$ cone with $\#Y_Y(\F_q) = q^4 + q^3 - q^2 > q^4$, or an elliptic $Q_4^-$ cone with $\#Y_Y(\F_q) = q^4 - q^3 + q^2$. The first three cases give $\#Z_T(\F_q) \ge q^4 \cdot q^2 = q^6$ via~\eqref{eq:proj-lb}. In the $Q_4^-$ cone case, summing the contributions of $y = 0$ ($q^5$ points), $y \in Y_Y(\F_q) \setminus \{0\}$ (at least $q^2$ points per $y$), and $y \in \F_q^5 \setminus Y_Y(\F_q)$ (at least $1$ point per $y$) yields
  \[
    \#Z_T(\F_q) \ge q^5 + (q^4 - q^3 + q^2 - 1)\,q^2 + (q^5 - q^4 + q^3 - q^2) = q^6 + q^5 + q^3 - 2 q^2 > q^6
  \]
  for every prime power $q \ge 2$, because $q^5 + q^3 - 2 q^2 = q^2(q^3 + q - 2) \ge 32 > 0$.
\end{itemize}

(2) For $T \in \F_2^{5 \times 5 \times c}$, the cases $\GR(T) \le 3$ (which covers all $c \le 3$) and $\GR(T) = 5$ follow as in~(1). Assume $\GR(T) = 4$, so $c \ge 4$ and we must show that $\#Z_T(\F_2) \ge 2^6 = 64$. By Lemma~\ref{lem:codim-sum}, either $d_X = 0$, $d_Y = 0$, or $C$ is a linear-product component (all of which already yield the bound), or by symmetry $d_Y = 1$ and $r_Y = 3$ with hypersurface $Y_Y = \{H(y_1,\dots,y_5) = 0\} \subset \A^5_{\F_2}$. Because $\rank N(y) \le 3$ on $Y_Y$ and not all $4 \times 4$ minors of $N(y)$ vanish identically (else $\GR(T) \le 3$), $H$ divides a nonzero $4 \times 4$ minor of $N(y)$ and hence $\deg H \le 4 < 5$. By the Chevalley--Warning theorem~\cite{Che35,War35}, $H(y_1,\dots,y_5) = 0$ has at least one nonzero solution $y_0 \in \F_2^5 \setminus \{0\}$. Since $\rank N(y_0) \le 3$, we have $\#(\ker N(y_0)(\F_2) \setminus \{0\}) \ge 2^{5-3} - 1 = 3$. Together with $(\{0\} \times \F_2^5) \cup (\F_2^5 \times \{0\})$ ($32 + 31 = 63$ points), we obtain $\#Z_T(\F_2) \ge 63 + 3 = 66 > 64$.

(3) Put $N_1 := \#\{x \in \F_q^a \setminus \{0\} : F(x) = 0\}$. Dual counting for the single $n \times n$ block $A_1(x)$ gives
\[
  q^n + (q^a - 1 - N_1) + q N_1 = \#Z_{A_1}(\F_q) = \sum_{v \in \F_q^n} q^{a - \rank N_{A_1}(v)} \ge q^a + (q^n - 1) q^{a - n} = 2 q^a - q^{a - n},
\]
whence $(q - 1) N_1 \ge q^a - q^{a - n} - q^n + 1$. For every $x \in \{F = 0\}(\F_q) \setminus \{0\}$, each block $A_j(x)$ ($1 \le j \le k$) has $\det A_j(x) = 0$, so $\corank A_j(x) \ge 1$ and $\#\ker M(x)(\F_q) \ge q^k$. Therefore
\begin{align*}
  \#Z_T(\F_q) &\ge q^{kn} + (q^a - 1 - N_1) + q^k N_1 = q^{kn} + q^a - 1 + \frac{q^k - 1}{q - 1}\,(q - 1) N_1 \\
  &\ge q^{kn} + q^a - 1 + \frac{q^k - 1}{q - 1}\bigl(q^a - q^{a - n} - q^n + 1\bigr) \\
  &= q^{a + k - 1} + q^{a - n}\,\frac{q^n(q + q^{k - 1} - 2) - (q^k - 1)}{q - 1} + \left(q^{kn} - \frac{q^k - 1}{q - 1}\,q^n + \frac{q^k - 1}{q - 1} - 1\right).
\end{align*}
Because $k \ge 2$ and $n \ge 2$, we have $q^n(q + q^{k-1} - 2) - (q^k - 1) = (q^{k+n-1} - q^k) + (q - 2)q^n + 1 > 0$, while $\frac{q^k - 1}{q - 1} \le q^k - 1$ and $kn \ge k + n$ imply $q^{kn} - \frac{q^k - 1}{q - 1} q^n \ge q^{k+n} - (q^k - 1) q^n = q^n > 0$ and $\frac{q^k - 1}{q - 1} - 1 \ge q > 0$. Thus $\#Z_T(\F_q) > q^{a + k - 1}$.
\end{proof}

\begin{remark}[Computational verification]\label{rem:cross-checks}
The only computer calculation invoked in any proof is the exact integer verification $\det_{\Z}(B_{30}) = +1$ (showing that all nine weight-graded diagonal blocks have determinant $\pm 1$) used for sharpness at $r = 6$ in Theorem~\ref{thm:ncrk-popcount}(2). This check is carried out in exact arithmetic by the ancillary script \texttt{scripts/verify\_all.py}, which also independently verifies small concrete instances of the constructions and inequalities in the paper.
\end{remark}

\subsection*{Open questions}
Three natural questions remain open. First, in Theorem~\ref{thm:ncrk-popcount}, $g(5) = 8$ whereas $\Alt_3 \oplus \Alt_3 \oplus E_{11}$ gives $\ncrk = 7$; it would be interesting to determine the exact maximum of $\ncrk(L)$ for matrix spaces of commutative rank $r = 5$ (and more generally the asymptotic growth of $2r - \max_{\crk(L)=r}\ncrk(L)$). Second, while Theorem~\ref{thm:gr3-complete} and Proposition~\ref{prop:higher-q173} establish $\AR_{\F_q}(T) \le \GR(T)$ for all convergent $3$-tensors with $\GR(T) \le 3$ as well as for convergent $4 \times b \times c$ and $5 \times 5 \times 5$ tensors, it remains open whether any convergent $3$-tensor with $\GR(T) = 4$ violates $\AR_{\F_q}(T) \le \GR(T)$ over some finite field $\F_q$. Third, Theorem~\ref{thm:order-d}(2) leaves the constant $C_d(q) = \sup_{T \neq 0} \AR_{\F_q}(T)/\GR(T)$ within $[d/2, d - 1]$ for $d \ge 3$; deciding whether $C_3(q) = 3/2$ or exceeds $3/2$ remains open even for $3$-tensors.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
{\sloppy
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
}

\end{document}